\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={The super-approximation conjecture over the rationals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\rr}{\mathfrak{r}}
\newcommand{\LL}{\mathfrak{L}}
\newcommand{\Gc}{\mathbb{G}}
\newcommand{\Gz}{\mathbb{G}^\circ}
\newcommand{\Gam}{\Gamma}
\newcommand{\Om}{\Omega}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Mat}{\mathrm{M}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\ASL}{\mathrm{ASL}}
\newcommand{\Cay}{\operatorname{Cay}}

\newcommand{\Zs}{\Z[1/q_0]}
\newcommand{\ball}[2]{#1^{\le #2}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\exdiv}{\parallel}
\begin{document}

\title[The super-approximation conjecture over $\Q$]{The super-approximation conjecture over $\Q$}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
Let $q_0\ge 1$ and let $\Omega$ be a finite symmetric subset of $\mathrm{GL}_d(\mathbb{Z}[1/q_0])$ generating an infinite group $\Gamma$. Let $\mathbb{G}$ be the Zariski closure of $\Gamma$ in $\mathrm{GL}_d$ and $\mathbb{G}^\circ$ its identity component. We prove that the Cayley graphs of the reductions $\pi_q(\Gamma)$ with respect to $\pi_q(\Omega)$, as $q$ runs over all positive integers prime to $q_0$, form a family of expanders if and only if $\mathbb{G}^\circ$ is perfect. This is the conjecture stated by Salehi Golsefidy and Zhang, which goes back to a question of Salehi Golsefidy and Varj\'u. When $\mathbb{G}^\circ$ is perfect, the random walk driven by $\Omega$ has a one-sided spectral gap on $L^2$ of the closure of $\Gamma$ in $\prod_{p\nmid q_0}\mathrm{GL}_d(\mathbb{Z}_p)$, and the lazy walk has a two-sided gap. The proof follows the program of Salehi Golsefidy through the sum-product theorem of Tang and Zhang in quotients of rings of integers, and the plan of Tang and Zhang of covering one part of the modulus and gluing further parts to it. A multilinear central polynomial evaluated on conjugation operators produces scalars in the centroid of a simple factor. The sum-product theorem turns them into a progression that fills a window of the congruence filtration on some local components. Other components are added in rounds, each of which extracts from a section of the covered group one element that is trivial on the covered components and shallow on many new ones. For groups with unipotent radical, vectors are extracted iteratively over many primes at once, using a quantitative bound on cocycles obtained from the Casimir element. All results have been formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $\Om$ be a finite set of invertible $d\times d$ matrices with rational entries, closed under inversion, and let $\Gam$ be the group it generates. Choose an integer $q_0\ge 1$ divisible by every prime that occurs in the denominators of the entries of elements of $\Om$, so that $\Gam\subset \GL_d(\Zs)$. For each positive integer $q$ prime to $q_0$, reduction modulo $q$ is a homomorphism $\pi_q$ from $\Gam$ onto a finite group $\pi_q(\Gam)$. The Cayley graph $\Cay(\pi_q(\Gam),\pi_q(\Om))$ has the elements of $\pi_q(\Gam)$ as vertices and an edge from $x$ to $sx$ for each $s\in\pi_q(\Om)$.

A family of finite graphs of bounded degree is a \emph{family of expanders} if there is $c>0$ such that in every graph of the family, every nonempty set $A$ of at most half the vertices has at least $c\abs{A}$ edges leaving it. Equivalently, the random walk on these graphs has a spectral gap bounded below independently of the graph. Following Salehi Golsefidy and Zhang~\cite[Definition~4]{SGZ}, we say that $\Gam$ has \emph{super-approximation} if the graphs $\Cay(\pi_q(\Gam),\pi_q(\Om))$, as $q$ runs over all positive integers prime to $q_0$, form a family of expanders. The question addressed here is which groups $\Gam$ have this property.

For $S$-arithmetic subgroups of semisimple groups the answer is classical. As recounted by Salehi Golsefidy~\cite[\S1.2.5]{SG17}, Margulis observed that finite quotients of a group with Kazhdan's property~(T) give expanders, and the work of Selberg, Kazhdan, Burger and Sarnak, Clozel, and Clozel and Ullmo, which we cite through~\cite[\S1.2.5]{SG17}, established the same for congruence quotients of $S$-arithmetic groups; see also~\cite[\S2]{Lub12}. In 1995 Lubotzky asked whether this is an algebraic phenomenon or an arithmetic one~\cite{Lub95}; we know his question through the account in~\cite[\S1.2.5]{SG17}. The question concerns \emph{thin} groups, which have infinite index in the ambient arithmetic group.

The candidate algebraic condition is expressed through the Zariski closure $\Gc$ of $\Gam$ in $\GL_d$ and its identity component $\Gz$. If $\Gz$ has a nontrivial abelian quotient, the graphs inherit large abelian quotients and cannot expand. The converse is the content of the problem.

\subsection{History}
Bourgain and Gamburd introduced the method on which all later work rests~\cite{BG08}. It derives expansion from three ingredients: non-concentration of the random walk in proper subgroups, growth of sets under multiplication, and high multiplicity of the representations of the finite group. They applied it to $\SL_2(\F_p)$ and then to $\SL_d(\Z/p^n\Z)$ for one fixed large prime~\cite[Theorem~1.1]{BG08b}, \cite[Theorem~1.1]{BG09}. Varj\'u treated square-free ideals in $\SL_d$ over rings of integers~\cite{Var12}.

In 2011 Salehi Golsefidy and Varj\'u proved that for square-free moduli the graphs expand if and only if $\Gz$ is perfect, that is, $[\Gz,\Gz]=\Gz$~\cite[Theorem~1]{SGV}. They asked whether perfectness suffices for all moduli with large prime factors~\cite[Question~2]{SGV}. Salehi Golsefidy stated the sufficiency for all moduli as a conjecture~\cite[Conjecture~16]{SG14}, and Lubotzky discussed the problem in the language of property~$(\tau)$~\cite[\S2, after Theorem~2.24]{Lub12}. In 2018 Salehi Golsefidy and Zhang stated the equivalence and called it ``the main conjecture on this subject''~\cite[Conjecture~5]{SGZ}: a finitely generated subgroup $\Gam$ of $\GL_{n_0}(\Zs)$ has super-approximation if and only if $\Gz=[\Gz,\Gz]$. Longo and Salehi Golsefidy call the same statement the super-approximation conjecture over $\Q$~\cite[Conjecture~3]{LSG}; see also~\cite[\S2]{GMM}. Salehi Golsefidy and Zhang note that removing restrictions on the moduli matters where super-approximation is combined with large sieve or thermodynamic techniques~\cite[\S1]{SGZ}.

\subsection{Main results}
Throughout, $q_0\ge 1$ is an integer, $\Om\subset\GL_d(\Zs)$ is a finite set with $\Om=\Om^{-1}$, and $\Gam=\langle\Om\rangle$. We identify algebraic subgroups of $\GL_d$ with their groups of points over an algebraic closure $\Qb$ of $\Q$. Precise definitions are given in Section~\ref{sec:prelim}.

\begin{theorem}\label{thm:main}
Suppose that $\Gam$ is infinite. Then $\Gam$ has super-approximation if and only if $\Gz$ is perfect.
\end{theorem}

Let $\widehat\Gam$ be the closure of $\Gam$ in $\prod_{p\nmid q_0}\GL_d(\Z_p)$, with its Haar probability measure, and let $T$ be the averaging operator $(Tf)(g)=\abs{\Om}^{-1}\sum_{s\in\Om}f(s^{-1}g)$ on $L^2(\widehat\Gam)$.

\begin{theorem}\label{thm:gap}
Suppose that $\Gam$ is infinite and $\Gz$ is perfect. Then there is $c<1$ such that every $\lambda<1$ in the spectrum of $T$ satisfies $\lambda\le c$. Moreover, the operator $(1+T)/2$ of the lazy walk has norm less than $1$ on the orthogonal complement of the constant functions.
\end{theorem}

\begin{corollary}\label{cor:ss}
If $\Gz$ is semisimple or absolutely almost simple, then $\Gam$ has super-approximation.
\end{corollary}

Here $\Gz$ is semisimple if it has no nontrivial connected normal solvable algebraic subgroup, and absolutely almost simple if it is noncommutative and has no proper nontrivial connected normal algebraic subgroup over $\Qb$. Corollary~\ref{cor:ss} has no hypothesis that $\Gam$ is infinite; for finite $\Gam$ the graphs have bounded size and the condition holds trivially.

\begin{remark}[Relation to the statements in the literature]\label{rem:relation}
Theorem~\ref{thm:main} is Conjecture~5 of~\cite{SGZ}. The hypothesis that $\Gam$ is infinite appears in~\cite[Theorem~1]{SG19} and is implicit in~\cite{SGZ,LSG}, whose definition of a family of expanders requires the number of vertices to tend to infinity. Question~2 of~\cite{SGV} asks only for sufficiency and only for moduli with large prime factors, a subfamily of the moduli considered here.

Several sources define the gap through absolute values of eigenvalues~\cite[\S1.3.1]{SG19}, \cite[p.~1]{SGZ}, \cite[Definition~2]{LSG}. Read literally, a uniform gap of that kind fails when some of the Cayley graphs are bipartite, for instance for $\SL_2(\Z)$ modulo $2$ with the generators $\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and their inverses. The proof of~\cite[Proposition~21]{SG19} reads the quantity as the second largest eigenvalue, Tang and Zhang use the one-sided form~\cite[\S2]{TZ}, and He and de Saxc\'e record the obstruction~\cite[remark after Theorem~4]{HdS24}; compare the remark after Proposition~1.6 in~\cite{Lub12}. Theorem~\ref{thm:gap} therefore gives a one-sided gap for $T$ and a two-sided gap for the lazy walk. Conjecture~3 of~\cite{LSG} is proved in the combinatorial sense, which its authors treat as equivalent to their spectral definition~\cite[\S1.1]{LSG}.
\end{remark}

\subsection{What was known}
For general perfect groups the equivalence was known for square-free moduli~\cite[Theorem~1]{SGV} and for moduli whose prime exponents are bounded by a fixed constant~\cite[Theorem~1]{SG19}. Expansion along any increasing sequence of moduli forces $\Gz$ to be perfect~\cite[Proposition~10]{SG19}; the necessity for square-free moduli is in~\cite[\S5.1]{SGV}. Salehi Golsefidy also treated prime power moduli~\cite[Theorem~1]{SG17}, \cite[Theorem~1]{SG19}. Tang and Zhang report an issue in the argument of~\cite{SG17} when there are several simple factors~\cite[Remark~2.8]{TZ}.

For unrestricted moduli the result was known only for particular groups.
\begin{itemize}
\item Bourgain and Varj\'u treated Zariski dense subgroups of $\SL_d(\Z)$~\cite[Theorem~1]{BV}.
\item He and de Saxc\'e treated subgroups of $\SL_d(\Z)$ with absolutely simple Zariski closure~\cite[\S6.1]{HdS22}, \cite[Theorem~2]{HdS24}.
\item C.~Zhang treated integral subgroups with closure $\SL_2^3$~\cite[Theorem~1.2]{CZ}.
\item Tang and Zhang treated $\SL_2\times\SL_2$ and $\ASL_2=\SL_2\ltimes\mathbb{G}_a^2$, allowing denominators~\cite[Theorems~1.2 and~1.3]{TZ}, and gave a proof for $\SL_2$ that adapts to groups with denominators~\cite[Remark~2.11]{TZ}.
\item Salehi Golsefidy and Zhang showed that the gap passes from a subgroup $\Gam_2$ to a larger group $\Gam_1$ when the identity component of the closure of $\Gam_2$ normally generates that of $\Gam_1$~\cite[Theorem~1]{SGZ}. This covers, for example, groups with almost $\Q$-simple closure that contain an infinite arithmetic subgroup of a semisimple group~\cite[Corollaries~6 and~7]{SGZ}.
\end{itemize}
The proofs of~\cite{BV,HdS22,HdS24,CZ} use equidistribution of random walks on a real torus and require integral matrices. In 2026 Tang and Zhang summarized the situation: ``If we require no restriction on moduli, all known results have restrictions on the Zariski closure''~\cite[\S1]{TZ}.

Several further results bear on the problem. Salehi Golsefidy, Mallahi-Karai and Mohammadi obtained a gap uniform over pairs of places for absolutely almost simple groups defined over $\Q$, without an integrality assumption~\cite[Theorem~2]{GMM}. Salehi Golsefidy and Srinivas bounded the gap on $\SL_2(\F_p)\times\SL_2(\F_p)$~\cite[Theorems~1 and~2]{SGS24} and on finite quotients of perfect groups~\cite[Theorems~D and~E]{SGS25} in terms of the gaps on the simple factors; in the latter the constants depend on the number of prime factors and on their exponent. Sabatini proved a bound of this kind for quasirandom groups~\cite[Theorem~1.1]{Sab}. Pham and Zhang obtained logarithmic diameter bounds at arbitrary moduli for integral groups whose closure is a product of groups $\SL_d$ or a special affine group~\cite{PZ}.

The route followed here was proposed by Salehi Golsefidy, who conjectured a bounded generation statement for sums and products in quotients of rings of algebraic integers~\cite[Conjecture~6]{SG20} and wrote that with it ``one might be able to prove super-approximation for semisimple groups (or at least absolutely almost simple groups)''~\cite[\S1.3]{SG20}. Tang and Zhang proved that conjecture~\cite[Theorem~1.3]{TZ23} and carried out the program for groups built from $\SL_2$, writing that the full conjecture ``has still remained a technical challenge''~\cite[\S1]{TZ}. Other recent work keeps restrictions: Sarkar retains a square-free hypothesis for $\mathrm{SO}(3,1)$ until the theorem of He and de Saxc\'e is available ``for semisimple algebraic groups''~\cite[Remark~1.2]{Sar}, and Becker and Breuillard reach perfect groups only for a bounded number of distinct primes~\cite[Remark~3.12]{BB}.

\subsection{Announced and related work}
He and de Saxc\'e wrote that they hoped to generalize their result in a forthcoming paper~\cite[p.~5]{HdS25}. We have not found such a paper.

Srinivas announced related joint work with Salehi Golsefidy. His research statement gives a ``Proposed corollary'' bounding the gap on the group of points modulo $n$ of a perfect group in terms of the gaps on its simple factors, and expresses the hope that its full version will ``help prove the Super-Approximation conjecture''~\cite[\S3.2.1, Theorem~4]{SriS}. A slide of December 2024 says that, together with~\cite{HdS22}, ``we have (hopefully), as a corollary, solved the Super-Strong Approximation conjecture for $\mathbb{N}$''~\cite[slide~24]{SriT}. His defense slides of June 2025 list the analogous result for perfect groups over $\Z_p$ among future directions and call it ``under completion''~\cite[slide~48]{SriD}. No manuscript or proof was public on 2 January 2027. If the announced transfer theorem exists, the gluing between factors and the passage to perfect groups in the present paper overlap it. That theorem is conditional on the gaps of the simple factors, and the input named for them covers only integral matrices.

An unrefereed collection of preprints by Ye, posted in December 2026, extracts scalars from adjoint operators on $\mathfrak{sl}_2$ by an alternating sum of products of three operators $\Ad(g)-\Ad(g^{-1})$ and feeds them to the sum-product theorem of Tang and Zhang, for one group of $2\times 2$ matrices at the primes $2$, $3$ and $7$~\cite[note~V08, \S\S4--5; note~V09, \S3]{Ye}. The alternating sum of triple products is a central polynomial for $3\times 3$ matrices, so this is an instance of the idea used in Section~\ref{sec:local}.

Earlier Lean projects treat the Bourgain--Gamburd method for $\SL_2(\F_p)$~\cite{Atlas} and as an abstract framework for orthogonal groups~\cite{Klem}.

\subsection{What is new}
To our knowledge, no unconditional proof of Theorem~\ref{thm:main} for every perfect group over $\Q$, allowing denominators, any number of simple factors, any centroid and any unipotent radical, was public before this one. The following tools also appear to be new.
\begin{enumerate}
\item Scalars in the centroid of a simple factor, obtained by evaluating a multilinear central polynomial on conjugation operators, and the choice of at most one local component per prime, so that a cyclic progression fills a full window of the congruence filtration (Section~\ref{sec:local}).
\item A gluing step between components over one prime that linearizes an arbitrary homomorphism and breaks it by a single conjugation (Section~\ref{sec:glue}).
\item A quantitative classification of cocycles on deep congruence subgroups by contraction against the Casimir element (Section~\ref{sec:cocycle}).
\item Iterative extraction of vectors over many primes at once (Section~\ref{sec:extract}).
\end{enumerate}

Much of the argument is known, and each ingredient is proved again in Lean in the form needed here. Besides the cases listed above, this includes bounded commutator width~\cite[Lemma~33]{SG19}; the reduction to bounded generation, the multiplicity bound for arbitrary moduli, the passage from growth to a spectral gap and propagation down the unipotent radical~\cite[\S\S2--3, Propositions~18 and~21, Lemma~25]{SG19}; the scheme of treating small and large exponents separately~\cite[\S\S3--5]{BV}; the sum-product theorem~\cite[Theorem~1.3]{TZ23}, proved here in a cardinality form over finitely many $p$-adic fields; and the plan of covering one piece of the modulus and gluing others to it, with the dichotomy for almost homomorphisms and the plan for groups with unipotent radical~\cite[Proposition~3.1, \S\S6 and~8]{TZ}. Further credits are given where the tools are used.

\subsection{Limits}
The size of the gap depends on the generating set $\Om$, and the constants produced by the proof are astronomically weak. The result concerns rational matrices and integer moduli. Arbitrary ideals of number fields are not covered, nor are the wider forms of the question over general finitely generated domains~\cite[Question~4]{SGV}, \cite[Conjecture~2.25]{Lub12}, \cite[Conjecture~4]{LSG} or in positive characteristic~\cite[Question~3]{SGV}. The gap of the walk itself is one-sided; only the lazy walk has a two-sided gap.

The Lean proof~\cite{Repo} has about 90{,}000 lines and assumes no result from the literature. This paper gives every idea and the nonstandard arguments. Routine verifications, among them the bookkeeping of constants and the standard algebra of algebraic groups and Lie algebras, are summarized, with pointers to the folders of the development that contain them. These pointers are relative to the folder \lean{SuperApproximation}.

\subsection{Outline of the proof}
\emph{Reductions.} Necessity (Section~\ref{sec:nec}) follows the known pattern: expansion passes to finite index subgroups, and an expander has abelian quotients of bounded order. For sufficiency we pass to a finite index subgroup and work with a model of its action on the Lie algebra.

\emph{From growth to expansion.} Call a finite symmetric set $A\subset\Gam$ \emph{heavy} for $q$ if it carries mass at least $q^{-\varepsilon}$ under the random walk of some length $n\ge C\log q$. By the Bourgain--Gamburd machine in the form of~\cite[Proposition~21]{SG19}, it suffices to show that products of boundedly many elements of a heavy set fill a proportion $q^{-\tau}$ of the quotient modulo $q$, and that representations new at level $q$ have dimension at least $q^\delta$ (Sections~\ref{sec:machine} and~\ref{sec:mult}).

\emph{The adjoint model.} We let $\Gam$ act by conjugation on a semisimple Lie algebra $\g$ over $\Q$. The algebra $E$ generated by $\ad\g$ is $\prod_i\End_{K_i}(\g_i)$, where the $\g_i$ are the simple factors and $K_i$ is the centroid of $\g_i$. Over $\Q_p$ each factor splits further into local components (Section~\ref{sec:model}).

\emph{Non-concentration.} A random walk on a group with connected perfect closure escapes exponentially fast from cosets of stabilizers of non-invariant subspaces. We deduce this from Furstenberg's argument on invariant measures in projective space at a place where the representation is unbounded. Applied to short walks, it gives non-concentration modulo $m$ on the zeros of any primitive linear form (Section~\ref{sec:escape}).

\emph{Bounded exponents.} For the part of $q$ with bounded exponents we follow~\cite{SGV,SG19}: Varj\'u's multi-scale growth theorem fills the square-free reduction, defects of a section supply elements of the first congruence layer, and commutators fill the deeper layers (Section~\ref{sec:bounded}).

\emph{Large exponents.} Choose at most one local component per prime, all inside one simple factor $\g_i$. Evaluating a multilinear central polynomial on conjugation operators, with one argument free, turns elements of $A$ into scalars in the centroid. The sum-product theorem (Section~\ref{sec:sp}) converts these scalars into a long cyclic progression. A fixed word that adds logarithms realizes the progression on one deep element, and combining several directions fills a window of the congruence filtration (Sections~\ref{sec:calc} and~\ref{sec:local}).

\emph{Gluing.} The remaining components are added in rounds. In each round we take a section of the covered group and examine its image in each new component. Either the section has many multiplicative defects, or it is close to a homomorphism that is deep, or close to a homomorphism that can be linearized. In each case one element is produced that is trivial on the covered components and shallow on many new ones; in the last case it comes from conjugating a lift and cancelling on the covered components (Section~\ref{sec:glue}). A ladder combines bounded and large exponents (Section~\ref{sec:ladder}).

\emph{Unipotent radical.} When $\Gz$ has nontrivial radical, we map to a semidirect product $\mathbb{H}\ltimes V$ with $V$ the abelianization of the radical (Section~\ref{sec:aff}). From a cover of the Levi quotient we build a section by taking a fixed power. Vectors are extracted iteratively, either from defects of the section or, when the section is close to a cocycle, from its difference with elements of $A$. The second case uses that a cocycle on a deep congruence subgroup is approximately a coboundary (Sections~\ref{sec:cocycle} and~\ref{sec:extract}). Finally the cover is propagated down the lower central series of the radical in the given embedding (Section~\ref{sec:return}).

\section{Preliminaries}\label{sec:prelim}

\subsection{Expansion and the Zariski closure}
A \emph{modulus} is a positive integer prime to $q_0$. For a modulus $q$ and $A\subset\pi_q(\Gam)$ let $\partial A$ be the set of pairs $(x,s)$ with $x\in A$, $s\in\pi_q(\Om)$ and $sx\notin A$. Coinciding reductions of elements of $\Om$ count once.

\begin{definition}\label{def:sa}
The group $\Gam$ (with the generating set $\Om$) has \emph{super-approximation} if there is $c>0$ such that $c\abs{A}\le\abs{\partial A}$ for every modulus $q$ and every nonempty $A\subset\pi_q(\Gam)$ with $2\abs{A}\le\abs{\pi_q(\Gam)}$.
\end{definition}

This is the lower bound on the Cheeger constant used in~\cite[\S1]{SGV}. The Zariski topology on $\GL_d(\Qb)$ is defined by polynomials in the $d^2$ matrix entries. Let $\Gc$ be the Zariski closure of $\Gam$ and $\Gz$ the union of the irreducible subsets of $\Gc$ containing $1$.

\begin{definition}\label{def:alg}
For a connected algebraic group $\mathbb{H}\subset\GL_d(\Qb)$, the derived group $[\mathbb{H},\mathbb{H}]$ is the Zariski closure of the subgroup generated by commutators of elements of $\mathbb{H}$, and $\mathbb{H}$ is \emph{perfect} if $[\mathbb{H},\mathbb{H}]=\mathbb{H}$. It is \emph{semisimple} if it has no nontrivial connected normal solvable algebraic subgroup, and \emph{absolutely almost simple} if it is noncommutative and its only connected normal algebraic subgroups are $\{1\}$ and $\mathbb{H}$.
\end{definition}

We use the standard facts that $\Gc$ and $\Gz$ are subgroups, that $\Gz$ is closed, irreducible, normal and of finite index in $\Gc$, that $\Gam\cap\Gz$ is Zariski dense in $\Gz$, that every finite index subgroup of $\Gam$ has the same identity component of its closure, and that $\Gz=\{1\}$ if and only if $\Gam$ is finite. The derived group of a connected group is a connected normal closed subgroup. These facts are proved in \lean{Algebraic/\allowbreak{}Zariski\allowbreak{}.lean}, \lean{Algebraic/\allowbreak{}Component\allowbreak{}.lean} and \lean{Algebraic/\allowbreak{}Derived\allowbreak{}.lean}.

\subsection{Walks, kernels and growth}
Let $\mu_n$ be the law of the product of $n$ independent uniform elements of $\Om$. For a subset $A$ of a group, $\ball{A}{C}$ is the set of products of at most $C$ elements of $A\cup A^{-1}$. We write $r\exdiv q$ when $r$ is an \emph{exact divisor} of $q$, that is, $r\mid q$ and $\gcd(r,q/r)=1$, and $v_p(q)$ for the exponent of $p$ in $q$.

Most of the analysis takes place in $\Gam$ itself, relative to a family of normal subgroups.

\begin{definition}\label{def:kfam}
A \emph{family of kernels} in a group $\Gam$, indexed by a divisor-closed set $\mathcal{F}$ of positive integers, assigns to each $q\in\mathcal{F}$ a normal subgroup $K(q)$ of finite index such that $K(q)\subset K(r)$ when $r\mid q$, $K(q)\cap K(r)\subset K(qr)$ when $q,r$ are coprime, $[\Gam:K(q)]\le q^M$ for a fixed $M$, and $[K(p^j),K(p^j)]\subset K(p^k)$ for $j\ge 1$ and $k\le 2j$.
\end{definition}

Unless stated otherwise $\mathcal{F}$ is the set of all moduli. Write $\abs{A}_K$ for the number of cosets of $K$ met by $A$. We say that $Y$ \emph{covers} $K$ if it meets every coset of $K$, and that $Y$ covers $K$ inside $H$ if it meets every coset of $K$ that meets $H$.

\begin{definition}\label{def:heavy}
A finite symmetric set $A\subset\Gam$ is \emph{$(\varepsilon,C)$-heavy} for $q$ if $\mu_n(A)\ge q^{-\varepsilon}$ for some $n\ge C\log q$. The family $K$ has \emph{growth} if for every $\tau>0$ there are $\varepsilon>0$, $C$ and $N_0$ such that for all $q\in\mathcal{F}$ with $q\ge N_0$ and every $(\varepsilon,C)$-heavy $A$,
\[
\abs{\ball{A}{C}}_{K(q)}\ge q^{-\tau}[\Gam:K(q)].
\]
A real function on $\Gam/K(q)$ is \emph{new} if it has mean zero and sums to zero on every coset of the image of $K(r)$ for each proper divisor $r$ of $q$. The family $K$ has \emph{multiplicity $\delta$} if for all large $q\in\mathcal{F}$ every nonzero space of new functions on $\Gam/K(q)$ that is invariant under right translation has dimension at least $q^\delta$.
\end{definition}

The two regimes of exponents and their combination use the following variants.

\begin{definition}\label{def:variants}
Let $K$ be a family of kernels.
\begin{enumerate}
\item \emph{Bounded growth at $L$}: for all $p_0$ and $\eta>0$ there are $\beta>0$, $C$, $N_0$ such that for $q\ge N_0$, every $s\exdiv q$ with all exponents at most $L$, and every $(\beta,C)$-heavy $A$ for $q$, there is $s'\exdiv s$ whose prime factors exceed $p_0$, with $s\le q^\eta s'$, such that $\ball{A}{C}$ covers $K(s')$.
\item \emph{Bounded commutator width at $L$}: there are $C$ and $p_0$ such that for every $q$ whose prime factors exceed $p_0$ and whose exponents are at most $L$, the products of at most $C$ commutators of elements of $\Gam$ cover $K(q)$.
\item \emph{Deep growth}: for every $\tau>0$ there are $\varepsilon>0$, $C$, $L_0$, $N_0$ such that for $q\ge N_0$, every $l\exdiv q$ with all exponents greater than $L_0$, and every $(\varepsilon,C)$-heavy $A$, one has $\abs{\ball{A}{C}}_{K(l)}\ge q^{-\tau}[\Gam:K(l)]$.
\item \emph{Deep covering}: under the same quantifiers, there are $l'\exdiv l$ and $e\mid l'$ with $e\cdot l/l'\le q^\tau$ such that $\ball{A}{C}$ covers $K(l')$ inside $K(e)$.
\item \emph{Covering growth}: the same conclusion with $l=q$.
\end{enumerate}
\end{definition}

Deep covering implies deep growth, since $[\Gam:K(l)]\le (e\cdot l/l')^M [K(e):K(l')]$. The following elementary inequality produces heavy sets inside subgroups.

\begin{lemma}\label{lem:sq}
If $A$ is finite and symmetric and $K\subset\Gam$ has finite index, then $\mu_n(A)^2\le[\Gam:K]\,\mu_{2n}(A^2\cap K)$.
\end{lemma}

\begin{proof}
By the Cauchy--Schwarz inequality over the cosets of $K$, the probability that two independent samples $x,y$ of $\mu_n$ both lie in $A$ and in the same coset is at least $\mu_n(A)^2/[\Gam:K]$. By symmetry $x^{-1}y$ has law $\mu_{2n}$.
\end{proof}

\section{Necessity and the semisimple case}\label{sec:nec}

\subsection{Transfer between a group and a finite index subgroup}
For a finite quotient $G$ of $\Gam$ with step law $w$, say that the walk has \emph{gap $c$} if $\langle w*f,f\rangle\le(1-c)\norm{f}_2^2$ for every $f$ of mean zero. By the discrete Cheeger inequality (\lean{Expansion/\allowbreak{}Cheeger\allowbreak{}.lean}; see~\cite[Proposition~1.5]{Lub12}), super-approximation is equivalent to a uniform gap $c>0$ over all $\pi_q(\Gam)$. In terms of the energy $\mathcal{E}_\Om(f)=\sum_{s\in\Om}\sum_x (f(x)-f(sx))^2$, a gap means $\mathcal{E}_\Om(f)\ge 2c\abs{\Om}\norm{f}_2^2$ for $f$ of mean zero. The energy of any fixed element of $\Gam$ is bounded by a constant multiple of $\mathcal{E}_\Om$, uniformly over finite quotients.

\begin{lemma}\label{lem:transfer}
Finite groups have super-approximation. Every finite index subgroup $\Delta\subset\Gam$ has a finite symmetric generating set, and for any such set, $\Delta$ has super-approximation if and only if $\Gam$ does.
\end{lemma}

\begin{proof}
For finite $\Gam$ the quotients have bounded order. Let $G$ be a finite quotient of $\Gam$, $H$ the image of $\Delta$ and $R$ a fixed set of coset representatives, $\abs{R}=k$.

Upward: split $f$ into its average over the cosets $Hx$ and the remainder. The gap on $H$ controls the remainder, and the energy of the elements of $R$ controls the average (\lean{Expansion/\allowbreak{}Compare\allowbreak{}.lean}).

Downward we follow Ab\'ert and Elek~\cite[Theorems~6 and~7]{AE}. For $B\subset H$ with $2k\abs{B}\le\abs{G}$, the saturation $\bigcup_{r\in R}r^{-1}B$ has at most $k\abs{B}$ elements, and its boundary in $G$ is controlled by the boundary of $B$ in $H$ with respect to the Schreier generators of $\Delta$. Hence small subsets of $H$ expand. Expansion of sets of size at most $\abs{H}/(2k)$ implies expansion of all sets of size at most $\abs{H}/2$: if a larger set $B$ has small boundary, one replaces it by an intersection with a right translate that is smaller by a fixed factor, and when every overlap with a right translate is either tiny or nearly full, $B$ itself has large boundary (\lean{Expansion/\allowbreak{}Shrink\allowbreak{}.lean}, \lean{Expansion/\allowbreak{}Down\allowbreak{}.lean}).
\end{proof}

\subsection{Necessity}
The result of this subsection is due to Salehi Golsefidy and Varj\'u~\cite[\S5.1]{SGV} and Salehi Golsefidy~\cite[Proposition~10]{SG19}.

\begin{lemma}\label{lem:abelian}
For every $k$ and $c>0$ there is $M$ such that no finite group whose Cayley graph on $k$ generators has Cheeger constant at least $c$ maps onto an abelian group with $M$ or more elements.
\end{lemma}

\begin{proof}
Let $\pi\colon G\to Q$ be a surjection onto an abelian group and $s_1,\dots,s_k$ the generators. The set $Q_n=\{\prod_i\pi(s_i)^{e_i}:0\le e_i<n\}$ has at most $n^k$ elements, and the boundary of its preimage is at most $k$ times the growth of the preimage from $n$ to $n+1$. While the preimage has at most half the elements of $G$, expansion forces $\abs{Q_{n+1}}\ge(1+c/k)\abs{Q_n}$, which is incompatible with polynomial growth for large $n$.
\end{proof}

\begin{proposition}\label{prop:nec}
If $\Gam$ is infinite and has super-approximation, then $\Gz$ is perfect.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:transfer} we may replace $\Gam$ by $\Gam\cap\Gz$ and assume $\Gc=\Gz$. Let $N=\Gam\cap[\Gc,\Gc]$. If $N$ has finite index, its closure is $\Gc$, so $\Gc$ is perfect. Otherwise choose $M$ as in Lemma~\ref{lem:abelian} and representatives $r_1,\dots,r_M$ of distinct cosets of $N$. For $i\ne j$ there is a polynomial $F_{ij}$ with integer coefficients that vanishes on the commutator subgroup of $\Gam$ but not at $r_i^{-1}r_j$; it is obtained from a polynomial over $\Qb$ by applying a $\Q$-linear form to its coefficients. For a prime $p$ larger than $q_0$ and than the numerators of all values $F_{ij}(r_i^{-1}r_j)$, the images of the $r_i$ in the abelianization of $\pi_p(\Gam)$ are distinct, contradicting Lemma~\ref{lem:abelian}.
\end{proof}

\subsection{Semisimple groups are perfect}

\begin{lemma}\label{lem:ssperf}
If $\Gz$ is semisimple or absolutely almost simple, then $\Gz$ is perfect.
\end{lemma}

\begin{proof}
If $\Gz$ is absolutely almost simple, its derived group is connected and normal, and it is nontrivial because $\Gz$ is noncommutative. Suppose $\Gz$ is semisimple and $W$ is an abelian ideal of its Lie algebra. Let $Z_1$ be the centralizer of $W$ in $\Gz$ and $Z_2$ the identity component of the centralizer in $\Gz$ of the Lie algebra of $Z_1$. Then $Z_2$ is a connected normal commutative subgroup whose Lie algebra contains $W$, so $W=0$. Thus the Lie algebra has nondegenerate Killing form and equals its derived algebra. Since the Lie algebra of $[\Gz,\Gz]$ contains all brackets, $[\Gz,\Gz]=\Gz$.
\end{proof}

\section{From growth to expansion}\label{sec:machine}

\subsection{The Bourgain--Gamburd machine}
The following is the analogue of~\cite[Proposition~21]{SG19} for families of kernels. It needs neither free generators nor initial flatness of the walk.

\begin{proposition}\label{prop:machine}
Let $\Om$ be a nonempty finite symmetric generating set of a group $\Gam$ and $K$ a family of kernels with growth and with multiplicity $\delta>0$. Then there is $c>0$ such that the walk on $\Gam/K(q)$ has gap $c$ for every $q\in\mathcal{F}$.
\end{proposition}

The proof combines three standard tools, formalized in \lean{Expansion/\allowbreak{}}.

\begin{lemma}[Flattening]\label{lem:flat}
For every $C$ there is $R$ with the following property. If $\nu$ is a symmetric probability measure on a finite group, $L\ge 2$ and $\norm{\nu}_2^2\le L\norm{\nu^{*4}}_2^2$, then there is a symmetric set $S\ni 1$ with $\nu^{*4}(S)\ge L^{-R}$ and $\abs{\ball{S}{C}}\le L^R/\norm{\nu}_2^2$.
\end{lemma}

This is the flattening lemma of Bourgain and Gamburd~\cite{BG08}. Its proof uses the noncommutative Balog--Szemer\'edi--Gowers theorem in the form of Tao~\cite[Theorem~5.4]{Tao}: a nonempty finite set $A$ with multiplicative energy at least $\abs{A}^3/L$ has a subset $B$ with $\abs{B}\ge\abs{A}/(8L)$ and $\abs{B^{-1}B}\le 2^{24}L^{10}\abs{B}$ (\lean{Expansion/\allowbreak{}Growth\allowbreak{}.lean}).

\begin{lemma}[Sarnak--Xue]\label{lem:sx}
Let $w$ be a symmetric function on a finite group $G$ and $V$ a space of functions on $G$ stable under left convolution with $w$ and under right translation. Suppose every nonzero right-invariant subspace of $V$ has dimension at least $m$. If $\rho\ge 0$, $n\ge 1$ and $\abs{G}\,\norm{w^{*n}}_2^2\le m\rho^{2n}$, then $\langle w*f,f\rangle\le\rho\norm{f}_2^2$ on $V$.
\end{lemma}

\begin{proof}
The largest eigenvalue $\lambda$ of convolution with $w$ on $V$ has a right-invariant eigenspace, of dimension at least $m$. Comparing the trace of convolution with $w^{*2n}$ on this eigenspace with its trace $\abs{G}\,\norm{w^{*n}}_2^2$ on all functions gives $m\lambda^{2n}\le\abs{G}\,\norm{w^{*n}}_2^2$. The argument goes back to Sarnak and Xue~\cite{SX}, which we know through~\cite[\S2.7]{SG19}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:machine}]
Given $\delta$, choose $\tau>0$ small, and then $\varepsilon$ and $C$ from growth. On $G=\Gam/K(q)$ start from $n_0\asymp C\log q$ and pass repeatedly from $n$ to $4n$. With $L$ a small power of $q$, Lemma~\ref{lem:flat} and growth show that each step divides the squared $\ell^2$ norm by $L$ until it is below $q^{O(\tau)}/\abs{G}$. After boundedly many steps, at some $n=O(\log q)$, Lemma~\ref{lem:sx} with $m=q^\delta$ gives a bound $1-c$ on the space of new functions (\lean{Expansion/\allowbreak{}Machine\allowbreak{}.lean}). Averaging over the image of $K(r)$ for $r\mid q$ gives commuting projections, so by induction on $q$ the same gap holds on all functions of mean zero. The finitely many small $q$ are handled by taking a minimum.
\end{proof}

\begin{corollary}\label{cor:machine}
Let $K$ be a family of kernels in $\Gam$ indexed by all moduli, with growth and multiplicity $\delta>0$. If for some fixed modulus $c_0$ every element of $K(qc_0)$ is congruent to $1$ modulo $q$, then $\Gam$ has super-approximation.
\end{corollary}

\begin{proof}
The gap on $\Gam/K(qc_0)$ descends to its quotient $\pi_q(\Gam)$, and Cheeger's inequality concludes.
\end{proof}

\begin{lemma}\label{lem:finer}
Let $J$ and $K$ be families of kernels with $J(q)\subset K(q)$ and $[K(q):J(q)]\le B^{\omega(q)}$, where $\omega(q)$ is the number of prime factors of $q$. If $K$ has growth, so does $J$.
\end{lemma}

\begin{proof}
We have $\abs{Y}_{J(q)}\ge\abs{Y}_{K(q)}$ and $\omega(q)=o(\log q)$, so $B^{\omega(q)}\le q^{\tau/2}$ for large $q$.
\end{proof}

\subsection{The gap on the profinite closure}

\begin{proposition}\label{prop:gap}
If $\Gam$ is infinite and has super-approximation, then the conclusion of Theorem~\ref{thm:gap} holds.
\end{proposition}

\begin{proof}
The group $\widehat\Gam$ is the inverse limit of the reductions modulo $q_n=\bigl(\prod_{p\le n,\,p\nmid q_0}p\bigr)^n$. By Cheeger's inequality the walk on each of them has a uniform gap $c$. Functions pulled back from these quotients are dense in $L^2(\widehat\Gam)$, so $\operatorname{Re}\langle Tf,f\rangle\le(1-c)\norm{f}^2$ for $f\perp 1$. Hence $(1-c,1)$ contains no spectrum of $T$, and since $T$ is a self-adjoint contraction, $\norm{(1+T)/2}\le 1-c/2$ on $1^\perp$ (\lean{Gap/\allowbreak{}}, \lean{Expansion/\allowbreak{}Hilbert\allowbreak{}.lean}).
\end{proof}

\section{The adjoint model}\label{sec:model}

\subsection{Definition}

\begin{definition}\label{def:lie}
A \emph{Lie model} is a Lie algebra $\g=\Q^D$, $D\ge 1$, with nondegenerate Killing form, whose bracket preserves the lattice $\Z^D$, together with a decomposition $\g=\bigoplus_{i=1}^r\g_i$ into simple factors and the action of the centroid $K_i$ of each $\g_i$, a number field whose ring of integers preserves $\Z^D$. Let $E=\prod_i\End_{K_i}(\g_i)\subset\Mat_D(\Q)$, let $Z=\prod_i K_i$ be its center and $\mathcal{O}=E\cap\Mat_D(\Z)$. For some fixed $R\ge 2$, products of exactly $R$ operators $\ad x$ span $E$.
\end{definition}

The operators on a semisimple Lie algebra over $\Q$ that commute with $\ad\g$ form a product of number fields, and the algebra generated by $\ad\g$ is their centralizer. Products of one fixed length suffice because every $\ad x$ is a combination of products of two adjoint operators (\lean{Algebraic/\allowbreak{}Centroid\allowbreak{}.lean}, \lean{Algebraic/\allowbreak{}Envelope\allowbreak{}.lean}). The lattice is chosen so that the rings of integers of the centroids preserve it (\lean{Algebraic/\allowbreak{}Frame\allowbreak{}.lean}).

A \emph{place} above a prime $p$ is a primitive idempotent $e$ of the reduction of $Z\cap\mathcal{O}$ modulo $p$. The \emph{reduction of $\Gam$ at $e$} is its quotient by the elements $g$ with $(\Ad g-1)e\equiv 0\pmod p$. Let $\Gc^+(\F_p)$ be the group generated by the automorphisms of $\g\otimes\F_p$ of order dividing $p$ that commute with the centroids. A matrix or vector over $\Q_p$ has \emph{depth} $a$ if all its entries lie in $p^a\Z_p$.

\begin{definition}\label{def:model}
An \emph{adjoint model} for $\Gam$ consists of a Lie model $\g$ and a homomorphism $\rho\colon\Gam\to\GL_D(\Zs)$ such that
\begin{enumerate}
\item each $\rho(g)$ is an automorphism of $\g$ lying in $E$;
\item the Zariski closure of $\rho(\Gam)$ is connected and perfect;
\item the differences $\rho(g)-1$ span $E$;
\item for all large primes $p\nmid q_0$, the reduction of $\rho(\Gam)$ modulo $p$ lies in $\Gc^+(\F_p)$;
\item if $p\nmid q_0$ and $\rho(g)-1$ has depth $16$, then $\log\rho(g)\in\ad(\g\otimes\Q_p)$.
\end{enumerate}
We write $\Ad g=\rho(g)$ and $\Gam(q)=\{g\in\Gam:\Ad g\equiv 1\pmod q\}$.
\end{definition}

The kernels $\Gam(q)$ form a family of kernels. Over $\Q_p$ each $K_i\otimes\Q_p$ is a product of finite extensions of $\Q_p$. A \emph{component} $\kappa$ over $p$ is a pair consisting of a factor $\g_i$ and one such field $L_\kappa$; it has an idempotent $e_\kappa\in Z\otimes\Q_p$ and a Lie algebra $\g_\kappa=e_\kappa(\g\otimes\Q_p)$, which is central simple over $L_\kappa$. Fixed rational data, such as the idempotents and matrix units of the components, have denominators bounded independently of $p$ and are integral for large $p$ (\lean{Adjoint/\allowbreak{}}).

\subsection{Construction}

\begin{definition}\label{def:linked}
An adjoint model is \emph{linked} to the given embedding, with a modulus $c$ and a bound $B$, through the family of kernels
\[
J(q)=\{g\in\Gam(q): g\equiv 1 \pmod{q/\gcd(q,c)}\},
\]
when the following hold. For $p\mid c$, every $g\in\Gam$ lies in $\Gam(p^{16})$ and $\Gam(p^n)\subset J(p^n)$. For $p\nmid c$ and every $n$, the index $[\Gam(p^n):J(p^n)]$ is at most $B$, $[\Gam(p^n),\Gam]\subset J(p^n)$, perfectness of $\Gam/\Gam(p^n)$ implies that of $\Gam/J(p^n)$, and $J(p^n)\cap\Gam(p^{n+1})\subset J(p^{n+1})$ for $n\ge 1$.
\end{definition}

\begin{proposition}\label{prop:setup}
If $\Gam$ is infinite and $\Gz$ is semisimple, some finite index subgroup of $\Gam$ has an adjoint model linked to the given embedding.
\end{proposition}

\begin{proof}
Replace $\Gam$ by $\Gam\cap\Gz$. The tangent space at $1$ cut out by rational polynomials vanishing on $\Gam$ is a rational form of the Lie algebra of $\Gz$, and conjugation gives $\rho$. Operators commuting with $\ad\g$ commute with $\rho(\Gam)$ because $\Gz$ is connected.

For large $p$, the elements of $\rho(\Gam)$ whose reduction lies in $\Gc^+(\F_p)$ form a subgroup of bounded index, by the counting in the proof of Proposition~\ref{prop:nori} below. A finitely generated group has one finite index subgroup contained in all subgroups of bounded index, which gives condition~(4).

Next compare $U=g-1$ with $V=\Ad g-1$ near the identity. Every linear form vanishing on the Lie algebra is the derivative at $1$ of an equation of $\Gam$, so the deviation of $U$ from the Lie algebra and the difference between $V$ and $\ad$ of the projection of $U$ are quadratically small, and $U$ is recovered from $V$ up to such errors. For logarithms the errors vanish. This gives condition~(5), the control at small primes and the agreement of deeper layers at large primes.

The centralizer of the Lie algebra in $\Gz$ is finite. By the Nullstellensatz there is a fixed integer polynomial vanishing on every entry of its elements, with a certificate in the ideal defining the centralizer. Modulo large $p$ this bounds the number of reductions of elements $g$ with $\Ad g\equiv 1$. Since $\Gz$ is connected, its elements are congruent to $1$ modulo the associative algebra generated by its Lie algebra, so the depth of $\Ad g-1$ controls the depth of commutators $[g,h]$.

Finally let $c$ be a product of suitable powers of the finitely many small primes and pass to a normal subgroup $\Delta$ that is deep at these primes. At each other prime $p$ the subgroup $[\Delta,\Delta]J(p)$ has index at most $B$ in $\Delta$. The intersection of these subgroups over all such $p$ therefore has finite index, and since the kernels are central, its joint reductions are perfect. Details are in \lean{Setup/\allowbreak{}}.
\end{proof}

\begin{corollary}\label{cor:lift}
Let an adjoint model be linked through $J$. If the kernels $\Gam(q)$ have growth and $J$ has multiplicity $\delta>0$, then $\Gam$ has super-approximation.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:finer} and Corollary~\ref{cor:machine} with $c_0=c$.
\end{proof}

\subsection{Reductions modulo large primes}
Statements about all large primes are deduced from the corresponding statements in ultraproducts of prime fields $\F_{p_n}$ with $p_n\to\infty$, which have characteristic zero (\lean{Nori/\allowbreak{}Ultraproduct\allowbreak{}.lean}).

\begin{lemma}\label{lem:jordan}
For each $D$ there is $N\ge 1$ such that for every prime $p$ and every representation of a finite group of order prime to $p$ in $\Mat_D(\F_p)$, the $N$-th powers of elements of the image commute.
\end{lemma}

\begin{proof}
Such a representation lifts to $\Z_p$ and specializes to $\C$, where Jordan's theorem applies (\lean{Nori/\allowbreak{}Jordan\allowbreak{}.lean}, \lean{Nori/\allowbreak{}Lift\allowbreak{}.lean}).
\end{proof}

Let $\mathrm{pr}\colon\Mat_D\to\g$ be the retraction of $\ad$ given by the Killing form and $w(g)=\mathrm{pr}(g^N-1)$, a conjugation-equivariant polynomial map. A set $H$ of automorphisms \emph{passes the test} on an idempotent $e$ of the center if no nonzero idempotent below $e$ kills $w(H)$.

\begin{proposition}[after Nori]\label{prop:nori}
For all large $p$ the following holds. Let $e$ be a central idempotent modulo $p$, $G$ a group of automorphisms supported on $e$ that spans the adjoint operators on $e$, and $H$ a subgroup of $G$ normalized by $G$ that passes the test on $e$. Then $H$ contains every element of order $p$ among the automorphisms supported on $e$.
\end{proposition}

\begin{proof}
In an ultraproduct, let $S$ be the set of logarithms of elements of order dividing $p$ in $H$. Its span is stable under $G$, hence under $\ad$, so it is an ideal $f\g$ for a central idempotent $f\le e$. On the complementary ideal $f'\g$, $f'=e-f$, the image of $H$ has order prime to $p$, so by Lemma~\ref{lem:jordan} its $N$-th powers commute. The span of $f'w(H)$ is again an ideal $f_1\g$. Since $w$ is equivariant and $g^N$ commutes with $h^N$ on $f'$, each $g^N$ fixes $f'w(h)$. Thus every $g^N$ is the identity on $f_1\g$, so $f_1w(H)=0$. The test gives $f_1=0$ and then $f'=0$. So $S$ spans $e\g$. Products of one-parameter groups through a basis taken from $S$ then give $\gg p^{\dim e\g}$ elements of $H$, while the whole group of automorphisms supported on $e$ has $O(p^{\dim e\g})$ elements. Thus $H$ has bounded index and contains every element of order $p$ (\lean{Nori/\allowbreak{}Core\allowbreak{}.lean}, \lean{Nori/\allowbreak{}Count\allowbreak{}.lean}, \lean{Nori/\allowbreak{}Nori\allowbreak{}.lean}).
\end{proof}

\begin{proposition}[Strong approximation]\label{prop:strong}
For every adjoint model there is $p_0$ such that for primes $p>p_0$ not dividing $q_0$:
\begin{enumerate}
\item the reduction of $\Gam$ at each place above $p$ is a nonabelian simple group of order at least $p$, and $\Gam/\Gam(p)$ is the direct product of these groups;
\item there is a fixed spanning orbit, in the sense of Definition~\ref{def:orbit} below, such that every subgroup $H\subset\Gam$ whose orbit points modulo $p$ lie in the zero set of no primitive linear form maps onto $\Gam/\Gam(p)$;
\item $\Gam(q)\Gam(r)=\Gam$ for coprime moduli $q,r$ with all prime factors above $p_0$, and for distinct such primes $p,p'$ every subgroup containing $\Gam(p)\cap\Gam(p')$ and mapping onto both $\Gam/\Gam(p)$ and $\Gam/\Gam(p')$ is all of $\Gam$.
\end{enumerate}
\end{proposition}

This is a form of Nori's theorem~\cite[Theorem~5.4]{Nori}.

\begin{proof}
The test vectors of $\rho(\Gam)$ span $\g$, so Proposition~\ref{prop:nori} identifies the reduction at each place with the group generated by elements of order $p$, and its normal subgroups are trivial or everything. For~(2) take the orbit of the identity under left multiplication by the $N$-th tensor power of $\operatorname{diag}(\Ad g,1)$, in integral coordinates on the span of these tensor powers. Both $\Ad g$ and $(\Ad g)^N$, hence $w(\Ad g)$, depend linearly on this tensor power, so a subgroup with full span passes the test.

By the Jacobson--Morozov theorem each factor contains, for large $p$, an element $u$ of order $p$ conjugate to $u^{t^2}$ for every $t\in\F_p^\times$. In a linear representation of characteristic different from $p$ in which $u$ acts nontrivially, the eigenvalues of $u$ include a full orbit under squares, so the dimension is at least $(p-1)/2$. Hence reductions at distinct large primes have no common quotient (\lean{Nori/\allowbreak{}}).
\end{proof}

\begin{lemma}\label{lem:quasi}
For every adjoint model there is $\kappa>0$ such that for each $B$ and all large $p$ the following holds. If $G$ is a perfect finite quotient of $\Gam$ and $N\supset\Gam(p)$ has central image of order at most $B$ in $G$, then every nonzero right-invariant space of mean-zero functions on $G$ has dimension at least $p^\kappa$.
\end{lemma}

\begin{proof}
Raising to a fixed power lifts the relation between $u$ and $u^{t^2}$ through the central extension, and the eigenvalue count applies.
\end{proof}

\begin{lemma}\label{lem:layers}
For large $p$, every $j\ge 1$ and every $x\in\Z^D$ there is $g\in\Gam(p^j)$ with $\Ad g\equiv 1+p^j\ad x\pmod{p^{j+1}}$. Every subgroup of $\Gam$ that maps onto $\Gam/\Gam(p)$ maps onto $\Gam/\Gam(p^2)$.
\end{lemma}

\begin{proof}
If $u$ has order dividing $p$ modulo $p$, then $\tilde u^p\equiv 1+p\log u\pmod{p^2}$ for every lift $\tilde u$, where $\log u$ is the truncated logarithm. These logarithms span $\g\otimes\F_p$, so the first layer is full in every subgroup covering the reduction. Deeper layers follow by taking commutators. Compare~\cite[\S4.1]{SG19}.
\end{proof}

\begin{proposition}[Openness]\label{prop:open}
For every adjoint model there is an integer $c\ge 1$ such that for every modulus $q$ and every $x\in\Z^D$ divisible by $p^{16+v_p(c)}$ for each $p\mid q$, some $g\in\Gam$ satisfies $\Ad g\equiv\exp(\ad x)\pmod q$.
\end{proposition}

\begin{proof}
At a fixed prime and for a normal subgroup $H$ of finite index, the span of the logarithms of deep elements of $H$ is stable under $E$ and meets every component, so it is everything. Products of powers of a fixed finite spanning family then fill an open set by successive approximation. At large primes Lemma~\ref{lem:layers} gives the same with no loss. To combine primes, one corrects an approximation prime by prime, using elements that are deep at the other primes. At small primes these come from powers prime to $p$ and from the derived series; at large primes the derived series of a fixed normal subgroup of finite index still covers the reductions (\lean{Adjoint/\allowbreak{}Open\allowbreak{}.lean}, \lean{Adjoint/\allowbreak{}Indep\allowbreak{}.lean}, \lean{Adjoint/\allowbreak{}OpenMain\allowbreak{}.lean}).
\end{proof}

\section{The multiplicity bound}\label{sec:mult}

\begin{proposition}\label{prop:mult}
If an adjoint model is linked through $J$, then $J$ has multiplicity $\delta$ for some $\delta>0$.
\end{proposition}

This corresponds to~\cite[Proposition~18]{SG19}. Let $\rho$ be a finite-dimensional complex representation. Say that a subgroup $D$ has a \emph{fan of size $m$} in a $D$-stable space $W$ if there is a nonzero $W'\subset W$, stable under every group element whose image commutes with that of $D$ and preserves $W$, such that $m\dim U\le\dim W$ for every $U\subset W'$.

\begin{lemma}\label{lem:fan}
Let $D_1,\dots,D_k$ be subgroups whose images commute pairwise, and suppose each $D_i$ has a fan of size $m_i$ in every nonzero $D_i$-stable space. Then every nonzero space stable under all $D_i$ has dimension at least $\prod_i m_i$.
\end{lemma}

\begin{proof}
Take $W'$ for $D_1$ in $W$. It is stable under $D_2,\dots,D_k$, so $\dim W'\ge\prod_{i\ge 2}m_i$ by induction.
\end{proof}

A fan arises when $W'$ is an eigenspace and $m$ elements of $D$ carry it into distinct eigenspaces of one operator. Two configurations give this: an element $u$ of order $p$ acting nontrivially and conjugate in $D$ to its square powers, with $m=(p-1)/2$; and a Heisenberg pair $x,y\in D$ whose commutator $z$ commutes with both, has $p$-power order and satisfies $\rho(z^{p^t})\ne 1$, with $m=p^{t+1}$.

\begin{proof}[Proof of Proposition~\ref{prop:mult}]
Complexify a space of new functions at level $q$. For each $p^n\exdiv q$, the elements congruent to $1$ modulo $q/p$ act nontrivially on every nonzero invariant subspace. Let $D_p$ be a suitable subgroup of the elements trivial modulo the other prime powers in $q$; these subgroups commute modulo $J(q)$. If $n$ is large, let $t=\lfloor n/10\rfloor$. Take an element $g$ of the last layer that acts nontrivially and write its logarithm as a sum of brackets. Proposition~\ref{prop:open} realizes the arguments of these brackets by elements $x_k,y_k$ of depth $4t$ such that the product of the $[x_k,y_k]^{p^t}$ agrees with $g$ modulo $J(q)$. One of the pairs is then a Heisenberg pair with $m=p^t$. If $p$ is large and $n$ is bounded, one uses an element conjugate to its square powers when $n\le 2$, lifted through the central kernel by a fixed power, and a Heisenberg pair across the layers when $n\ge 3$; in both cases $m\ge p/3$. The remaining boundedly many prime powers contribute a constant factor. By Lemma~\ref{lem:fan}, $q\le C(\dim)^{K}$ for fixed $C,K$ (\lean{Multiplicity/\allowbreak{}}).
\end{proof}

\section{Escape and non-concentration}\label{sec:escape}

Salehi Golsefidy and Varj\'u proved escape from subgroups by a ping-pong argument in representations that are unbounded over local fields~\cite[Proposition~7, \S3]{SGV}. The argument below also works at such a place, but obtains the exponential decay from the absence of invariant measures.

\subsection{Escape from stabilizers}

\begin{proposition}\label{prop:escape}
Let $\rho\colon\Gam\to\GL_r(\Q)$ be a homomorphism whose image has connected perfect Zariski closure. There is $c>0$ such that for all $n\ge 1$:
\begin{enumerate}
\item if $\rho(\Gam)\ne\{1\}$, then $\mu_n(\rho(g)=x)\le e^{-cn}$ for every $x\in\GL_r(\Q)$;
\item if $W\subset\Q^r$ is a subspace not invariant under $\rho(\Gam)$, then $\mu_n(\rho(g)W=\rho(x)W)\le e^{-cn}$ for every $x\in\Gam$.
\end{enumerate}
\end{proposition}

Call a function on $\Gam$ \emph{polynomial} if it is a polynomial in the entries of $\rho(g)$. Because the closure is connected and perfect, a polynomial function that vanishes on a finite index subgroup or on the commutator subgroup vanishes identically. Consequently every multiplicative polynomial function is $1$, every additive one is $0$, a representation with polynomial coefficients and finite image is trivial, it has determinant $1$ on every invariant subspace, and a subspace with finite orbit is invariant (\lean{Escape/\allowbreak{}Rigid\allowbreak{}.lean}).

\begin{lemma}[after Furstenberg]\label{lem:furst}
Let a group $G$ act linearly on a finite-dimensional space $V$ over a locally compact nondiscrete normed field $K$, preserving a nonzero subspace $N$ and acting trivially on $V/N$. Suppose that every nonzero subspace with finite orbit is invariant and contains $N$, and that the action on $N$ is unbounded and has determinant $1$. Then the projective space $\mathbb{P}(V)$ carries no $G$-invariant Borel probability measure.
\end{lemma}

\begin{proof}
This is the argument of~\cite{Fur}. Let $\mu$ be invariant and $P$ a subspace of least dimension with $\mu(\mathbb{P}(P))>0$. Its orbit is finite, so $P$ is invariant and contains $N$. Take $g_k$ with $\norm{\tau(g_k)|_N}\to\infty$ and a projection $\pi$ onto $P$. After rescaling and passing to a subsequence, $c_k\,\tau(g_k)\pi$ converges to a nonzero operator $b$, which has nontrivial kernel in $N$ because of the determinant condition. The restriction of $\mu$ to $\mathbb{P}(P)$ charges no proper subspace of $P$, in particular not $\ker b$, so it is carried by the range of $b$, a proper subspace of $P$. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:nomeas}
Under the hypotheses of Lemma~\ref{lem:furst}, let $\Om$ be a finite symmetric generating set of $G$. There is $c>0$ such that $\mu_n(gx=y)\le e^{-cn}$ for all $x,y\in\mathbb{P}(V)$ and $n\ge 1$.
\end{lemma}

\begin{proof}
Consider the averaging operator on finitely supported functions on $\mathbb{P}(V)$. If its quadratic form came arbitrarily close to $1$ on unit vectors $f_k$, a weak limit of the measures with weights $f_k^2$ would be invariant. So the operator has norm $\theta<1$ on $\ell^2$ of the discrete space, and the transition probabilities are at most $\theta^n$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:escape}]
Let $\rho$ be a representation with polynomial coefficients on a rational space $V$. We show that $\mu_n(\rho(g)v\in\Q\,\rho(x)v)\le e^{-cn}$ uniformly over non-fixed $v$ and all $x$.

\emph{Reduction to cocycles.} For an invariant subspace $M\subset V$, consider the vectors $v$ with $\rho(g)v-v\in M$ for all $g$, and induct on $M$. Let $M'\subset M$ be a maximal proper invariant subspace, $\tau$ the action on $M/M'$ and $\kappa_v(g)$ the image of $\rho(g)v-v$ in $M/M'$. This is a polynomial cocycle. If it vanishes, the inductive hypothesis applies; this is always so when $\tau$ is trivial. Otherwise note that $\kappa_{\rho(g)v}(h)=\kappa_v(hg)-\kappa_v(g)$, so it suffices to bound the probability that the translate of a nonzero cocycle under the action $(g\cdot\kappa)(h)=\kappa(hg)-\kappa(g)$ is proportional to a given cocycle.

\emph{Cocycles.} Let $\tau$ be nontrivial and irreducible. Its image is infinite, so its coefficients are unbounded in $K=\R$ or some $K=\Q_p$. The base change of $\tau$ to $K$ is completely reducible, by averaging against dual bases for the trace form of the enveloping algebra (\lean{Escape/\allowbreak{}Casimir\allowbreak{}.lean}). Choose an irreducible summand $N$ on which $\tau$ is unbounded and an equivariant projection onto it. A nonzero rational cocycle has nonzero projection. On the finite-dimensional space of polynomial cocycles with values in $N$, the translate $g\cdot\kappa$ differs from $\kappa$ by the coboundary of $\kappa(g)$, and the coboundaries form a copy of $N$ contained in every nonzero invariant subspace. Lemmas~\ref{lem:furst} and~\ref{lem:nomeas} apply (\lean{Escape/\allowbreak{}Local\allowbreak{}.lean}, \lean{Escape/\allowbreak{}Reduce\allowbreak{}.lean}).

Part~(1) follows by choosing one non-fixed vector, and part~(2) by applying the statement to the Pl\"ucker vector of $W$ in an exterior power.
\end{proof}

\subsection{Non-concentration}

\begin{lemma}\label{lem:subspace}
Let $\rho$ be as in Proposition~\ref{prop:escape} and $v\in\Q^r$. There are $C$ and $c>0$ such that $\mu_n(\rho(g)v\in W)\le Ce^{-cn}$ for every $n$ and every subspace $W\subset\Q^r$ that does not contain the orbit $\rho(\Gam)v$.
\end{lemma}

\begin{proof}
Induct on $\dim W$. If $W$ is invariant the probability is $0$. Otherwise split the walk into two halves $g$ and $h$ and let $\phi$ be the probability in question. By symmetry $\phi$ equals the probability that $\rho(h)v\in\rho(g)W$. By Cauchy--Schwarz, $\phi^2$ is at most the probability that $\rho(h)v\in\rho(g)W\cap\rho(g')W$ for independent $g,g'$. The event $\rho(g)W=\rho(g')W$ is controlled by Proposition~\ref{prop:escape}, and otherwise the intersection has smaller dimension.
\end{proof}

\begin{definition}\label{def:orbit}
A \emph{spanning orbit} is given by a homomorphism $\rho\colon\Gam\to\GL_r(\Zs)$ whose image has connected perfect Zariski closure and a vector $v\in\Zs^r$ such that $\rho(\Gam)v$ spans $\Q^r$. An integral linear form $\ell\in\Z^r$ is \emph{primitive} modulo $m$ if for each prime $p\mid m$ some coefficient of $\ell$ is prime to $p$.
\end{definition}

\begin{proposition}\label{prop:nonconc}
For every spanning orbit there are $C\ge 1$ and $c>0$ such that for every modulus $m$, every form $\ell$ primitive modulo $m$ and every $n\ge C\log 2m$,
\[
\mu_n\bigl(m\mid \ell(\rho(g)v)\bigr)\le C m^{-c}.
\]
In an adjoint model the same holds for the events $m\mid \ell(\Ad g)-b$, where $\ell$ is an integral linear form on $\mathcal{O}$ that is primitive modulo $m$ and $b\in\Z$.
\end{proposition}

\begin{proof}
After $n_0$ steps the coordinates of $\rho(g)v$, multiplied by a common denominator that is a power of $q_0$, are integers of size at most $B^{n_0+1}$. Choose $n_0\asymp\log m$ so that $r!\,B^{r(n_0+1)}<m$. Any $r$ orbit points reached in $n_0$ steps on which $\ell$ vanishes modulo $m$ have determinant divisible by $m$ and smaller than $m$ in absolute value, hence zero. These points therefore lie in a proper subspace of $\Q^r$, and Lemma~\ref{lem:subspace} gives the bound for $n=n_0$. For larger $n$, condition on the remaining $n-n_0$ steps; this replaces $\ell$ by another form with trivial annihilator modulo $m$.

For the second statement, take the orbit of $(1,1)$ in $E\times\Q$ under $(y,t)\mapsto(\Ad g\,y,t)$, in integral coordinates on the lattice $\mathcal{O}\times\Z$. It spans because the differences $\Ad g-1$ span $E$ (\lean{Affine/\allowbreak{}AffineForms\allowbreak{}.lean}, \lean{Affine/\allowbreak{}AdjointForms\allowbreak{}.lean}).
\end{proof}

\begin{corollary}[Selection]\label{cor:sel}
For every spanning orbit and $\vartheta>0$ there are $c>0$ and $C$ such that the following holds for all large moduli $q$. Let $I$ be a finite set of primes not dividing $q_0$, with exponents $e_p$ satisfying $\prod_{p\in I}p^{e_p}\le q$ and forms $\ell_p$ primitive modulo $p$. Then for $n\ge C\log q$,
\[
\mu_n\Bigl(\sum_{p\in I:\ p^{e_p}\mid\ell_p(\rho(g)v)}e_p\log p>\vartheta\log q\Bigr)\le q^{-c}.
\]
\end{corollary}

\begin{proof}
Let $w_p=e_p\log p$. By the Chinese remainder theorem and Proposition~\ref{prop:nonconc}, the events for all $p$ in a subset $J\subset I$ occur together with probability at most $Ce^{-c\sum_J w_p}$. With $s=c/2$, the indicator of the event is at most $e^{-s\vartheta\log q}\prod_p(1+e^{sw_p}\mathbf{1}_p)$. Expanding the product bounds the left side by $C\exp\bigl(-s\vartheta\log q+\sum_{p\in I}e^{-sw_p}\bigr)$. The sum in the exponent is $o(\log q)$ because the primes are distinct.
\end{proof}

In applications, if $A$ is $(\varepsilon,C)$-heavy with $\varepsilon<c$, some element of $A$ violates the event of Corollary~\ref{cor:sel}.

\section{Bounded exponents}\label{sec:bounded}

In this section $\Gam$ carries an adjoint model. The plan is that of~\cite[\S4]{SGV} and~\cite[\S4]{SG19}.

\begin{proposition}\label{prop:bounded}
For every $L$, the family of kernels $\Gam(q)$ has bounded growth at $L$ and bounded commutator width at $L$.
\end{proposition}

\subsection{Growth at one place}
A finite group $G$ is \emph{$m$-quasirandom} if every nonzero right-invariant space of real functions of mean zero on $G$ has dimension at least $m$.

\begin{lemma}[Gowers]\label{lem:gowers}
If $G$ is $m$-quasirandom with $m>0$ and $X,Y,Z\subset G$ satisfy $8\abs{G}^3\le m\abs{X}\abs{Y}\abs{Z}$, then $XYZ=G$.
\end{lemma}

\begin{proof}
For $f$ of mean zero, $\norm{a*f}_2^2\le m^{-1}\abs{G}\norm{a}_2^2\norm{f}_2^2$, by the trace argument of Lemma~\ref{lem:sx}. Apply this to the indicators of $X$ and $Y$ and pair with the indicator of $gZ^{-1}$ (\lean{Multiscale/\allowbreak{}Gowers\allowbreak{}.lean}). The argument is due to Gowers~\cite{Gow}; we know it in this form through~\cite[pp.~40--41]{SGV}.
\end{proof}

\begin{proposition}[Product theorem]\label{prop:product}
There are $\delta_0>0$ and $p_0$ such that for every reduction $G$ of $\Gam$ at a place above a prime $p>p_0$ and every symmetric generating set $X\ni 1$ of $G$, one has $\abs{\ball{X}{3}}\ge\min(\abs{X}^{1+\delta_0},\abs{G})$.
\end{proposition}

This is the theorem of Breuillard, Green and Tao~\cite[Theorem~2.3]{BGT} and of Pyber and Szab\'o, which we know through~\cite[\S4, Theorem~C]{SGV}.

\begin{proof}[Outline of the proof]
Suppose there are counterexamples with $p\to\infty$ and $\delta_0\to 0$. Represent them faithfully on one absolutely simple factor of $\g$ over an ultraproduct of algebraic closures of the $\F_p$. Let $d$ be the dimension of the factor. The Larsen--Pink inequality~\cite{LP} in the form of~\cite[Theorem~4.1]{BGT} says that a subset of a ball around $X$ whose limit has dimension $k$ has at most $\abs{X}^{k/d+o(1)}$ elements (\lean{Dimension/\allowbreak{}}, \lean{Product/\allowbreak{}LarsenPink\allowbreak{}.lean}). Read off a Cartan subalgebra of rank $r$ and root vectors from the Engel subalgebra of a regular element. If a maximal torus contains one regular element of $X^2$, it contains about $\abs{X}^{r/d}$ of them, and so does every neighbouring conjugate torus. The property spreads to all conjugates, and counting them gives $\abs{G}\le\abs{X}^{1+o(1)}$ (\lean{Product/\allowbreak{}Grow\allowbreak{}.lean}). This contradicts Lemma~\ref{lem:gowers} and quasirandomness, since $\ball{X}{3}\ne G$ (\lean{Product/\allowbreak{}Balls\allowbreak{}.lean}, \lean{Product/\allowbreak{}Main\allowbreak{}.lean}).
\end{proof}

\subsection{Multi-scale growth}
Write $H\lesssim_L K$ if $[H:H\cap K]\le L$. A finite group $G$ satisfies \emph{Varj\'u's hypotheses} with parameters $(L,m,\delta_0)$ if $G$ is nonabelian simple, every proper subgroup has index at least $\abs{G}^{1/L}$, $XYZ=G$ whenever $\abs{X}\abs{Y}\abs{Z}\ge\abs{G}^{3-1/L}$, the conclusion of Proposition~\ref{prop:product} holds with exponent $\delta_0$, and $G$ has a hierarchy of subgroups in the following sense. There are conjugation-invariant classes $\mathcal{C}_0=\{\{1\}\}$ and $\mathcal{C}_1,\dots,\mathcal{C}_m$, together with at most $\log\abs{G}$ further classes above them, of proper nontrivial subgroups, such that every proper subgroup is $\lesssim_L$ some member and the intersection of two distinct members of one class is $\lesssim_L$ a member of some lower class $\mathcal{C}_j$.

\begin{theorem}[Varj\'u]\label{thm:varju}
Let $L\ge 2$, $m$, $\delta_0>0$ and $0<\varepsilon<1$. There are $\delta>0$, $C$ and $M$ with the following property. Let $G=G_1\times\dots\times G_n$, where each $G_i$ has order at least $M$ and satisfies Varj\'u's hypotheses with parameters $(L,m,\delta_0)$. If $X\subset G$ is symmetric, contains $1$, satisfies $\abs{X}<\abs{G}^{1-\varepsilon}$ and $\abs{X\cap gH}\le[G:H]^{-\varepsilon}\abs{G}^\delta\abs{X}$ for every coset of every proper subgroup $H$, then $\abs{\ball{X}{C}}\ge\abs{X}^{1+\delta}$.
\end{theorem}

This is a form of Varj\'u's theorem~\cite{Var12}, which we know through~\cite[\S4, Proposition~B]{SGV}. There the conclusion holds with $C=3$.

\begin{proof}[Outline of the proof]
Pass to a large subset $A\subset X$ that is regular along the tree of prefixes: the number of possible values of the $i$-th coordinate after a given prefix, the \emph{degree} at $i$, depends only on $i$.

\emph{Small degrees.} In one factor, consider words in which independent uniform elements of a set are interleaved with constants. With high probability over the constants, the law of such a word gives little mass to cosets of members of the hierarchy, level by level, and then the product theorem increases the entropy. Summing conditional entropies over the coordinates gives growth when coordinates of small degree carry enough weight (\lean{Multiscale/\allowbreak{}Tree\allowbreak{}.lean}, \lean{Multiscale/\allowbreak{}OneScale\allowbreak{}.lean}, \lean{Multiscale/\allowbreak{}SmallDeg\allowbreak{}.lean}).

\emph{Large degrees.} Let $I$ be the set of coordinates of large degree. The ball of radius $3$ projects onto $\prod_{i\in I}G_i$. Choosing lifts gives an approximate homomorphism from this product to the product over the complement, which is close to a homomorphism $\varphi$. Non-concentration on the graph of $\varphi$ yields an element of a bounded ball that is trivial on $I$ and nontrivial in many other coordinates, and its conjugates under $X$ give growth (\lean{Multiscale/\allowbreak{}LargeDeg\allowbreak{}.lean}).
\end{proof}

\begin{lemma}\label{lem:factors}
There are $L\ge 2$, $m$, $\delta_0>0$ and $p_0$ such that the reductions at all places above primes $p>p_0$ satisfy Varj\'u's hypotheses with parameters $(L,m,\delta_0)$.
\end{lemma}

\begin{proof}
The bounds on indices and on mixing follow from Lemmas~\ref{lem:quasi} and~\ref{lem:gowers}. For the hierarchy, attach to $H\subset G$ the span $B(H)$ of the images of its preimage under the tensor power representation of Section~\ref{sec:model}. The class $\mathcal{C}_j$ consists of the proper nontrivial subgroups $K$ with $\dim B(K)=j$ that contain every element whose image lies in $B(K)$. Every proper $H$ lies in such a $K$, and $B(K_1\cap K_2)$ is a proper subspace of $B(K_1)$ when $K_1\ne K_2$ lie in one class (\lean{Product/\allowbreak{}Hierarchy\allowbreak{}.lean}).
\end{proof}

\begin{lemma}\label{lem:cosets}
There are $c>0$, $C$ and $p_0$ such that for every square-free modulus $q$ with prime factors above $p_0$, every subgroup $H\supset\Gam(q)$, every $x\in\Gam$ and every $n\ge C\log 2q$, one has $\mu_n(xH)\le[\Gam:H]^{-c}$.
\end{lemma}

\begin{proof}
Let $J$ be the set of $p\mid q$ at which the image of $H$ is proper. By Proposition~\ref{prop:strong}(3) and Goursat's lemma, $H$ maps onto the reduction modulo the product of the other primes, so $[\Gam:H]\le(\prod_J p)^{D^2}$. For $p\in J$ some primitive form vanishes modulo $p$ on the orbit points of $H$ in Proposition~\ref{prop:strong}(2). Combine these forms and apply Proposition~\ref{prop:nonconc}. The mass of a coset is at most the square root of the mass of $H$ under the walk of double length.
\end{proof}

\subsection{Filling the layers}
It suffices to treat moduli all of whose prime factors are large, measuring loss and mass against the radical of the modulus (\lean{Bounded/\allowbreak{}FillReduction\allowbreak{}.lean}).

\begin{proof}[Proof of Proposition~\ref{prop:bounded}]
\emph{Square-free moduli.} The reduction modulo a product of large primes is the product of the reductions at the places above them. Combining Theorem~\ref{thm:varju} with Lemma~\ref{lem:flat} and Lemma~\ref{lem:cosets}, the walk becomes almost uniform after boundedly many quadruplings of its length. Hence a heavy set $A$ has large image, and $A^3$ projects onto the product over most coordinates (\lean{Multiscale/\allowbreak{}Flatten\allowbreak{}.lean}, \lean{Bounded/\allowbreak{}SquareFree\allowbreak{}.lean}).

\emph{The first layer.} Let $I$ be a set of large primes and $s$ a section of $\Gam\to\Gam/\Gam(\prod_I p)$ with values in a bounded ball. For $p\in I$ identify the layer $\Gam(p^j)/\Gam(p^{j+1})$ with $(\Z/p)^D$. If $W$ is a proper invariant subgroup of the first layer, the defects $s(xy)^{-1}s(x)s(y)$ lie outside $W$ for more than $1/2000$ of the pairs $(x,y)$. Otherwise the section would be close to a homomorphism modulo $W$, contradicting Lemma~\ref{lem:layers} (\lean{Bounded/\allowbreak{}Extract\allowbreak{}.lean}; compare~\cite[\S4.2]{SG19}). A random subsum of boundedly many independent defects therefore leaves $W$ with probability at least $1/4$. Choosing such sums in rounds, one obtains boundedly many seeds whose orbits generate the whole first layer at most primes of $I$.

\emph{Filling a module.} Let a finite group $G$ act on a finite abelian group $V$, and suppose that subsets of $G$ of density at least $1/K$ fill $G$ in three factors. If $B\subset V$ is symmetric, invariant and contains $0$ and $\abs{13B}\le K\abs{B}$, then $6B$ contains $(g-1)v$ for every $g\in G$ and $v\in\langle B\rangle$. This is the affine conjugating trick of~\cite[Lemma~1.8]{EMPS}. After boundedly many rounds of growth, every vector of the first layer is a bounded sum of differences of conjugates of the seeds, simultaneously at all remaining primes (\lean{Tools/\allowbreak{}Orbit\allowbreak{}.lean}, \lean{Bounded/\allowbreak{}First\allowbreak{}.lean}).

\emph{Deeper layers.} Each element of $\g\otimes\F_p$ is a sum $\sum_k[a_k,y_k]$ with fixed $a_k$. Commutators of elements of the first layer with elements of the $j$-th layer therefore fill the $(j+1)$-st. Correcting the cover layer by layer gives a cover modulo $p^L$ at most primes.

\emph{Commutator width.} In each simple factor the set of commutators generates, so by Proposition~\ref{prop:product} every element is a product of boundedly many commutators. In deeper layers use commutators with fixed first arguments, and glue the primes by the Chinese remainder theorem (\lean{Bounded/\allowbreak{}Width\allowbreak{}.lean}; compare~\cite[Lemma~33]{SG19}).
\end{proof}

\section{Sum-product over $p$-adic fields}\label{sec:sp}

\subsection{Two combinatorial lemmas}

\begin{lemma}[Almost homomorphisms]\label{lem:ahom}
Let $G$ be a finite group, $H$ a group and $\psi\colon G\to H$ a map, and let $N$ be the number of pairs $(x,y)$ with $\psi(xy)\ne\psi(x)\psi(y)$. If $12N\le\abs{G}^2$, some homomorphism $f\colon G\to H$ differs from $\psi$ at no more than $2N/\abs{G}$ points. In particular, either $2000N>\abs{G}^2$ or $\psi$ agrees with a homomorphism on more than $97.7\%$ of $G$.
\end{lemma}

\begin{proof}
This is the dichotomy of~\cite[Proposition~3.1]{TZ}. Let $f(x)$ be the most frequent value among the candidates $\psi(xy)\psi(y)^{-1}$, $y\in G$. At every $x$ at least five sixths of the candidates agree with $f(x)$. For any $x,y$ some $u$ then gives agreeing candidates for $x$, $y$ and $xy$, which shows $f(xy)=f(x)f(y)$ (\lean{Bilinear/\allowbreak{}AlmostHom\allowbreak{}.lean}).
\end{proof}

\begin{lemma}[Bilinear covering]\label{lem:bilin}
Let $V$ be a finite abelian group killed by $r\ge 1$ with $t^D\abs{tV}=\abs{V}$ for all $t\mid r$, let $\beta\colon V\times V\to V$ be biadditive and $X\subset V$ nonempty. There are $d\mid r$ with $d\abs{X}^4\le\abs{V}^4$ and $x_0\in X$ such that every element of $d^2\langle\beta(V,V)\rangle$ is a sum of $2(D+2)$ differences $\beta(x-x_0,y-x_0)-\beta(x'-x_0,y'-x_0)$ with $x,y,x',y'\in X\cap(x_0+dV)$.
\end{lemma}

\begin{proof}
The estimate is modelled on~\cite[Lemma~A.1]{TZ23}. Choose $d\mid r$ and a coset $x_0+dV$ maximizing $(d^D\abs{X\cap(x_0+dV)})^4/d$. Then $Y=(X-x_0)\cap dV$ is spread out at every scale in $dV$: at most $s^{1/4-D}\abs{Y}$ of its points lie in any coset of $sdV$. For such a set and a character $\chi$ of order $s$ on the group generated by $\beta(dV,dV)$, Cauchy--Schwarz and orthogonality of characters give $s\,\bigl|\sum_{x,y\in Y}\chi(\beta(x,y))\bigr|^4\le\abs{Y}^8$. There are at most $s^D$ characters killed by $s$, so Fourier inversion shows that sums of $2(D+2)$ differences fill that group, which contains $d^2\langle\beta(V,V)\rangle$ (\lean{Bilinear/\allowbreak{}}).
\end{proof}

\subsection{The statement}
For a subset $A$ of a commutative ring, $\sum_{C_3}A^{C_2}$ denotes the set of sums of $C_3$ products of $C_2$ elements of $A$.

\begin{theorem}\label{thm:sp}
Let $D,L\in\Z_{\ge 0}$ and $\delta>0$. There are $\tau>0$ and integers $k,C_1,C_2,C_3$ with $k,C_2\ge 1$ such that the following holds. Let $p_1,\dots,p_m$ be distinct primes, $F_i$ an extension of $\Q_{p_i}$ of degree at most $D$ with ring of integers $\mathcal{O}_i$, and $u_i\ge 1$ integers with $W=\sum_i u_i\log p_i$. Let $A\subset\prod_i\mathcal{O}_i$ be a finite set meeting at least $e^{\delta kW}$ classes modulo $\prod_i p_i^{ku_i}\mathcal{O}_i$. Then there are $J\subset\{1,\dots,m\}$ with $\sum_{i\in J}u_i\log p_i\ge\tau W$, elements $t_i\in p_i^{s_i}\mathcal{O}_i\setminus p_i^{s_i+1}\mathcal{O}_i$ and integers $s_i$ with $s_i+Lu_i\le C_1u_i$ for $i\in J$, such that for every $z\in\Z$ there are $a,a'\in\sum_{C_3}A^{C_2}$ with
\[
zt_i-(a_i-a'_i)\in p_i^{s_i+Lu_i}\mathcal{O}_i\qquad\text{for all }i\in J.
\]
\end{theorem}

This is a variant of the theorem of Tang and Zhang~\cite[Theorem~1.3]{TZ23}, which proves~\cite[Conjecture~6]{SG20}. Their proof follows Bourgain's scheme for $\Z/q\Z$, based on Fourier decay of multiplicative convolutions and on a successive gluing of places~\cite[\S1]{TZ23}. The proof below treats all places at once and uses the dichotomy for almost homomorphisms. We measure depths in \emph{units}, one unit at the $i$-th place being $u_i$ powers of $p_i$, and call $w_i=u_i\log p_i$ the weight of $i$.

\subsection{The proof}

\emph{Descent.} Keep one representative of each class and call the resulting set $T$. A box of depth $(a_i)$ has logarithmic size $\ell(a)=\sum_i (a_i/e_i)\log p_i$, where $e_i$ is the ramification index. Choose a box $x_0+\prod_i\varpi_i^{a_i}\mathcal{O}_i$ inside the given range maximizing $\log\abs{T\cap\text{box}}+\beta\,\ell(a)$, where $\beta=\delta/2$. The set $T'$ of points in this box satisfies $\abs{T}\le e^{\beta\ell(a)}\abs{T'}$, and every subbox of additional depth $n$ contains at most $e^{-\beta\ell(n)}\abs{T'}$ points of $T'$. Since the points are distinct, the remaining depth below the box is large on a set of places of definite weight. Restrict to these places and among them to the heaviest class of places of one common degree $d$. Rescale by $y_i=\varpi_i^{-a_i}(x_i-x_{0,i})$. From now on a scalar is \emph{realizable of degree $n$} if, after undoing the scaling, it is a bounded sum of differences of products of $n$ elements of $A$ (\lean{SumProduct/\allowbreak{}Descent\allowbreak{}.lean}, \lean{SumProduct/\allowbreak{}Outer\allowbreak{}.lean}).

\emph{Covering by random dilates.} Let $G=\prod_i\mathcal{O}_i/p_i^{Mu_i}\mathcal{O}_i$ for a fixed number $M$ of units. For $K$ with $K\beta\ge 6D$ and a vector $\xi\in(\prod_i\mathcal{O}_i)^K$, map tuples of points of $T'$ to $\xi\cdot(y^{(1)},\dots,y^{(K)})\in G$. By non-concentration, the expected collision energy for random $\xi$ is less than twice that of the uniform measure. Hence for some $\xi$ the differences of values fill $G$, and there is a section $\sigma\colon G\to(\prod_i\mathcal{O}_i)^K$ of $v\mapsto\xi\cdot v$ whose values have realizable coordinates of degree $1$. The vector $\xi$ itself need not be realizable.

\emph{Frames.} At one place, a \emph{frame} for integral vectors $Y_1,\dots,Y_r\in\mathcal{O}_i^K$ consists of integral vectors $W_1,\dots,W_r$ with dual integral forms $f_1,\dots,f_r$ and a matrix expressing the $Y_j$ in terms of the $W_j$; its \emph{loss} $g$ is the valuation of the determinant of that matrix. The residual of $v$ is $\operatorname{res}(v)=v-\sum_j f_j(v)W_j$. Adding a vector whose residual has valuation less than $b$ increases the loss by less than $b$.

Consider the defects $\sigma(x)+\sigma(y)-\sigma(x+y)$, which lie in the kernel of $\xi$ modulo $M$ units. Start with empty frames. In each round, if at places of at least half the current weight at most $1/32$ of the defects have residual shallower than $b=N$ units, stop. Otherwise add one random subsum of defects to all frames, keeping those of the other places where it extends the frame. After at most $K$ rounds we have $r\le K$ common realizable vectors $Y_j$ and a set of places of definite weight where the loss is at most $rb$ and defects outside the frame are rare (\lean{SumProduct/\allowbreak{}Frame\allowbreak{}.lean}, \lean{SumProduct/\allowbreak{}Loop\allowbreak{}.lean}).

\emph{An additive map.} At each such place, Lemma~\ref{lem:ahom} corrects $x\mapsto\operatorname{res}\sigma(x)$ to a map $\Phi$ additive modulo $b$. Since $\xi$ kills the $W_j$ modulo $M$ units minus the loss, $\Phi(x)$ has a unit coordinate whenever $x_i$ is a unit. Because the primes are distinct, $\Phi$ depends only on $x_i$ modulo $b$.

\emph{A realizable form.} For integral vectors $c_0,\dots,c_r$ the form $v\mapsto\det\bigl(c_j\cdot v_l\bigr)_{j,l}$, where $(v_l)=(v,Y_1,\dots,Y_r)$, vanishes on the $Y_j$ and has values of valuation at least $g$. Starting from the forms of the frame, replace the $c_j$ one at a time by random realizable vectors, keeping the places where the value at $\operatorname{res}\Phi(1)$ stays shallow; non-concentration makes this possible. Multiplying by a padding factor chosen in the same way gives a form $\lambda$ whose values have the fixed degree $2K+3$ (\lean{SumProduct/\allowbreak{}Rows\allowbreak{}.lean}). Thus $\varphi=\lambda\circ\Phi$ is a scalar-valued additive map on $G_N=\prod_i\mathcal{O}_i/p_i^{Nu_i}\mathcal{O}_i$ with $\varphi(1)$ of controlled depth.

\emph{Endgame.} For each $\gamma\in G_N$ choose a shift $h$ and set $F(\gamma)=\lambda(\sigma(\gamma+h)-\sigma(h))$, so that $F(\gamma)$ agrees with $\varphi(\gamma)$ outside places of weight at most $1/8$ of the total. Pass to a subset $X\subset G_N$ of density at least $2^{-m}$ on which the set of disagreeing places is constant, and discard those places. Apply Lemma~\ref{lem:bilin} to the biadditive map $(\gamma,\gamma')\mapsto\varphi(\gamma)\varphi(\gamma')$ on the homocyclic group $G_N$. Discard the places where the resulting scale $d_0$ is divisible by $p_i^{16u_i}$. On the remaining places the progression with step $d_0^2\varphi(1)^2$ is realized by sums of differences of products of values of $F$ (\lean{SumProduct/\allowbreak{}End\allowbreak{}.lean}, \lean{SumProduct/\allowbreak{}Core\allowbreak{}.lean}). Undoing the scaling and rounding depths to powers of $p_i$ completes the proof. The choice of parameters is in \lean{SumProduct/\allowbreak{}Param\allowbreak{}.lean}.

\section{Exponential calculus and windows}\label{sec:calc}

\subsection{The $p$-adic exponential}

\begin{lemma}\label{lem:exp}
Let $x,y\in\Mat_d(\Q_p)$ have depths $a,b\ge 16$. Then $\exp$ and $\log$ are mutually inverse bijections between $p^a\Mat_d(\Z_p)$ and $1+p^a\Mat_d(\Z_p)$, $\exp(x)^k=\exp(kx)$, and
\begin{align*}
\log(\exp x\exp y)&\equiv x+y &&\pmod{p^{a+b-8}},\\
\log[\exp x,\exp y]&\equiv [x,y] &&\pmod{p^{a+b+\min(a,b)-8}},\\
\exp(x)\,y\exp(-x)&\equiv y+[x,y] &&\pmod{p^{2a+b-8}}.
\end{align*}
\end{lemma}

These are standard; compare~\cite[Appendix~B]{HdS24}. In Lean they are derived in a filtration in which division by $n!$ costs fewer than $n$ levels, and the Baker--Campbell--Hausdorff theorem, that logarithms of products stay in a Lie subalgebra, is proved by comparing logarithmic derivatives (\lean{Calculus/\allowbreak{}}).

\begin{lemma}[Exact sums]\label{lem:sum}
For all $N$ and $k$ there are a word $w$ in $N$ letters and integers $\Delta\ge 1$ and $a_0$ such that for every prime $p$, every $d$, every $a\ge a_0$ and all $x_1,\dots,x_N\in p^a\Mat_d(\Z_p)$,
\[
\log w(\exp x_1,\dots,\exp x_N)\equiv \Delta\,(x_1+\dots+x_N)\pmod{p^{ka}}.
\]
\end{lemma}

\begin{proof}
This is~\cite[Lemma~24]{HdS24}, after~\cite[Lemma~3.5]{ABRS}. Start with the product of the letters. If $\log w\equiv \Delta\sum_i x_i$ below degree $n$ in formal power series, replace $w(g)$ by $w(g)^{2^n}w(g^2)^{-1}$. The term of degree $n$ cancels and $\Delta$ is multiplied by $2^n-2$ (\lean{Calculus/\allowbreak{}SumWord\allowbreak{}.lean}).
\end{proof}

\subsection{A central polynomial}

\begin{lemma}[Formanek, Razmyslov]\label{lem:central}
For every $n\ge 1$ there is a multilinear polynomial $F(X_1,\dots,X_s)=\sum_{\sigma}c_\sigma X_{\sigma(1)}\cdots X_{\sigma(s)}$, $s\ge 1$, with integer coefficients, whose values on $\Mat_n(\Q)$ are scalar matrices and not all zero.
\end{lemma}

\begin{proof}
Central polynomials were found by Formanek~\cite{Formanek}, whose paper we know only in fragments and through~\cite[\S\S1 and~3.1]{DK}, and by Razmyslov~\cite[Theorem~1]{Razmyslov}. We follow Razmyslov's method. Let $c(x)=\sum_{\sigma}\operatorname{sgn}(\sigma)\prod_{i=1}^{n^2}y_ix_{\sigma(i)}z_i$ be the Capelli polynomial. Replacing one $x_i$ at a time by $ax_i$ and summing gives $n\tr(a)\,c(x)$, because an alternating form in $n^2$ arguments transforms by the trace of the operator applied, which is $n\tr(a)$. Write each monomial of this sum as $u\,a\,v$ and replace it by $v\,w\,u$, for a new variable $w$. The resulting polynomial $F$ satisfies $\tr(Fa)=n\tr(a)\tr(c(x)w)$, so $F=n\tr(c(x)w)\cdot 1$. Suitable matrix units give a nonzero value.
\end{proof}

\subsection{Windows}
A \emph{Lie lattice} is a Lie ring $\LL$ in a Lie subalgebra $V$ of $\Mat_d(\Q_p)$ with $p^c(V\cap\Mat_d(\Z_p))\subset\LL\subset V\cap\Mat_d(\Z_p)$. Its \emph{loss} is $\omega=c+8$; the estimates of Lemma~\ref{lem:exp} hold in the filtration $p^i\LL$ with $8$ replaced by $\omega$.

\begin{definition}\label{def:fills}
A \emph{system of components} for a group $G$ consists of a subgroup $H\subset G$ and, for each index $i$, a prime $p_i$, a Lie lattice $\LL_i$ over $\Q_{p_i}$, depths $a_i\ge 2\omega_i$ and $m_i$, and a map $\log_i\colon H\to p_i^{a_i}\LL_i$ turning products into products of exponentials. A set $Y\subset G$ \emph{fills the window} $[s,e)$ on a set $\mathcal{C}$ of indices if for every family of targets $t_i\in p_i^{s_i}\LL_i$ there is one $y\in Y\cap H$ with $\log_i y\in p_i^{s_i}\LL_i$ and $t_i-\log_i y\in p_i^{e_i}\LL_i$ for all $i\in\mathcal{C}$.
\end{definition}

Below we drop the index $i$ and the subscript of $p$; all depths may depend on $i$. An element is \emph{trivial} on $\mathcal{C}$ if it lies in $H$ and has depth $m$ there. If $Y$ fills $[s,e)$ and $Y'$ fills $[s',e')$ with $a\le s\le s'\le e$, then $YY'$ fills $[s,e')$.

Fix an exact-sum word $\mathfrak{S}$ with factor $\Delta$ dividing $p^\kappa$ in $\Z_p$, such that $\log_i\mathfrak{S}(y_1,\dots,y_N)\equiv\Delta\sum_j\log_i y_j\pmod{p^m\LL}$. Write $\mathfrak{S}_c(y)$ for the exact sum of the elements $c_jy_jc_j^{-1}$ and $y_j^{-1}$; its logarithm is $\Delta\sum_j(\Ad c_j-1)\log y_j$.

\begin{lemma}\label{lem:fill}
Let $u_j\in p^\mu\LL$ satisfy $\sum_j[u_j,\LL]\supset p^{\mu+\chi}\LL$, and let $\gamma\ge\max(2\omega,\chi+\omega+1)$. Every element of $p^{\gamma+\mu+\chi}\LL$ equals $\sum_j(\exp(\ad z_j)-1)u_j$ for some $z_j\in p^\gamma\LL$.
\end{lemma}

\begin{proof}
Successive approximation, using that $(\exp(\ad z)-1)u\equiv[z,u]$ to first order.
\end{proof}

The next three lemmas play the roles of~\cite[Lemmas~3.25, 3.34 and~3.41]{TZ}.

\begin{lemma}[Deepening]\label{lem:deepen}
Suppose that on each component of $\mathcal{C}$ there are $f_1,\dots,f_n\in\LL$ with $\sum_j[f_j,\LL]\supset p^\chi\LL$, where $\chi\ge 0$, $\gamma\ge a$, $4(\chi+\omega)\le\gamma$ and $m\le 3\gamma+N\lfloor\gamma/4\rfloor$. If $Y$ fills $[\gamma,3\gamma)$ on $\mathcal{C}$, then $\ball{Y}{(1+4n)^N}$ fills $[\gamma,m)$ on $\mathcal{C}$.
\end{lemma}

\begin{proof}
Choose $y_j\in Y$ with $\log y_j\equiv p^\gamma f_j$. If a set fills $[\gamma,e)$, the products $\prod_j[y_j,w_j]$ with $w_j$ in that set fill $[e,e+\lfloor\gamma/4\rfloor)$. Multiply and iterate.
\end{proof}

\begin{lemma}[Spreading]\label{lem:spread}
Let $B$ fill $[\gamma,m)$ on $\mathcal{U}$ and let $y\in H$ be trivial on $\mathcal{Q}$ with $\log y\notin p^\rho\LL$ on $\mathcal{U}$. Suppose that on each component of $\mathcal{U}$ there are chains $Z_j=\ad f_{j,R}\cdots\ad f_{j,1}$ with $f_{j,l}\in\LL$ such that $\sum_j[Z_jx,\LL]\supset p^\chi\LL$ for every $x\in\LL\setminus p\LL$, and that $\gamma\ge a$, $\chi+(R+1)\kappa+\omega+1\le\gamma$ and $\rho+(R+2)\gamma\le m$. Then the elements trivial on $\mathcal{Q}$ in a ball whose radius is a fixed multiple of that of a ball containing $B\cup\{y\}$ fill $[\rho+(R+2)\gamma,m)$ on $\mathcal{U}$.
\end{lemma}

\begin{proof}
Realize each chain by iterating conjugation differences with elements of $B$ whose logarithms are $p^\gamma f_{j,l}$. This gives elements $u_j$, trivial on $\mathcal{Q}$. Then take $\mathfrak{S}_w(u)$ with $w_j\in B$ chosen by Lemma~\ref{lem:fill}.
\end{proof}

\begin{lemma}[Shifting]\label{lem:shift}
Let $w_1,\dots,w_n\in H$ have depth $v\ge a$ on $\mathcal{C}_0$, with $\sum_j(\Ad w_j-1)p^s\LL\supset p^{s+v+e}\LL$ modulo $p^m\LL$ for all $s$, and let $\delta\ge\max(v+e+\kappa,0)$. Put $\mathcal{T}(Y)=\{\mathfrak{S}_w(y):y_j\in Y\}$. If $Y\subset H$ fills $[\zeta,m)$ on $\mathcal{C}\subset\mathcal{C}_0$ and $\zeta+l\delta\le m$, then $\mathcal{T}^l(Y)$ has depth $\min((l+1)a,m)$ on $\mathcal{C}_0$ and fills $[\zeta+l\delta,m)$ on $\mathcal{C}$.
\end{lemma}

\begin{proof}
Each application of $\mathcal{T}$ adds $a$ to the depth of every element and moves the top of the window down by at most $\delta$.
\end{proof}

Finally, if $Y$ fills $[\zeta,m)$ on $\mathcal{Q}$ with elements of depth $\eta$ on $\mathcal{U}$ and $Y'$ fills $[\eta,m)$ on $\mathcal{U}$ with elements trivial on $\mathcal{Q}$, then $YY'$ fills both windows.

\begin{lemma}[Linearization]\label{lem:lin}
Let $\Lambda=\prod_k p^{\zeta_k}\LL_k$ over finitely many Lie lattices above one prime $p$, and let $\LL$ be another, with $\zeta_k,s\ge 2\omega$ and $\ell+\omega\le\zeta_k,s$ for the respective losses. If $f\colon\Lambda\to p^s\LL$ is a homomorphism modulo $p^{s+\ell}\LL$ for the group laws in logarithmic coordinates, then some $\Q_p$-linear map $T$ satisfies $Tx\in p^s\LL$ and $Tx-f(x)\in p^{s+\ell}\LL$ for all $x\in\Lambda$.
\end{lemma}

\begin{proof}
Along lines the group law is addition, so $f(nx)\equiv nf(x)$ and $f$ kills $p^\ell\Lambda$. The product of $x$ and $y$ differs from $x+y$ by a factor in $p^\ell\Lambda$, and in the target the law is additive modulo $p^{s+\ell}\LL$. Hence $f$ is additive, and $T$ is defined by its values on a basis.
\end{proof}

\section{The local construction}\label{sec:local}

Tang and Zhang fill a window on one factor $\SL_2$ by producing many commuting matrices, diagonalizing them over a quadratic extension and applying the sum-product theorem to the eigenvalues~\cite[\S5]{TZ}. Here the scalars come from a central polynomial and live in the centroid. The later steps, turning a progression into a window by conjugation and deepening it by commutators, follow~\cite[\S\S5.4--5.6]{TZ}.

\subsection{Setting}
Fix an adjoint model. There is $c$ such that for every prime $p$ the following losses are at most $c$: the denominators of the idempotents $e_\kappa$; the comparison between $\g$ and $\ad\g$; the inversion of a local scalar; and the cost of moving one element of $\g_\kappa$ to another by an element of $E\otimes\Q_p$ (\lean{Adjoint/\allowbreak{}Good\allowbreak{}.lean}, \lean{Local/\allowbreak{}Span\allowbreak{}.lean}). The lattice $\LL_\kappa$ consists of the integral elements of $\ad\g_\kappa$. A fixed family of chains of adjoint operators over $\Q$, through which every matrix unit of $E$ factors, satisfies the hypotheses of Lemmas~\ref{lem:deepen} and~\ref{lem:spread} on every component with loss $c$.

\begin{definition}\label{def:cfg}
Let $l$ be a modulus, $T\ge 1$ and $n_a\ge 1$. The \emph{unit} at $p\mid l$ is $t_p=\lfloor v_p(l)/T\rfloor$, assumed to be at least $c+16$. The system of components over $l$ is indexed by the components $\kappa$ over the primes $p\mid l$, with $H=\Gam\bigl(\prod_p p^{n_at_p+c}\bigr)$, $a=n_at_p$, $m=v_p(l)$ and $\log_\kappa g=e_\kappa\log\Ad g$. The \emph{weight} of a set $\mathcal{C}$ of components is $w(\mathcal{C})=\sum_{\kappa\in\mathcal{C}}t_p\log p$. The set $\mathcal{C}$ is \emph{thin} if it contains at most one component over each prime.
\end{definition}

We write $[k,m)$ for the window starting at depth $kt_p$ and ending at $m=v_p(l)$. There are at most $r_0=\sum_i[K_i:\Q]$ components over one prime. Numbering the components of each factor over each prime partitions all components into $r_0$ thin \emph{classes}, each inside one factor.

\begin{proposition}\label{prop:local}
For every $\theta>0$ there are $n_a,n_z,T_0$ and $\rho>0$, and for every $T\ge T_0$ there are $B,t_0,L_0,K$ and $\varepsilon>0$, with the following property. Let $t_p\ge t_0$ for all $p\mid l$ and let $\mathcal{C}$ be a thin set of components of one factor $\g_i$ whose weight is at least $L_0$ and at least $\theta$ times the weight of all components. If $A$ is finite and symmetric and $\mu_n(A)\ge e^{-\varepsilon w(\mathcal{C})}$ for some $n\ge K(1+w(\mathcal{C}))$, then there is $\mathcal{C}'\subset\mathcal{C}$ with $w(\mathcal{C}')\ge\rho\,w(\mathcal{C})$ such that $\ball{A}{B}\cap H$ fills $[n_z,m)$ on $\mathcal{C}'$.
\end{proposition}

\subsection{Selection}
A \emph{test} at $\kappa$ is given by a linear map $\Phi$ on $\Mat_D(\Q_p)$, a matrix $b$ and an integer $v$ such that $\Phi(x)$ has depth less than $v$ for some integral $x\in E\otimes\Q_p$. An element $g$ passes the test with tolerance $k$ if $\Phi(\Ad g)-b$ has depth less than $v+kt_p$. One coordinate of $\Phi$, suitably rescaled, gives a primitive affine form on $\mathcal{O}$. By Proposition~\ref{prop:nonconc} the probability of failing the tests on a thin set $J$ is at most $Ce^{-c'kw(J)}$. For arbitrary $J$ one restricts to its heaviest class. As in the proof of Corollary~\ref{cor:sel}, the probability that the failed tests have total weight more than $\vartheta$ is then at most $Ce^{-c''k\vartheta+N}$, where $N$ is the number of components and $c''>0$. If the mass of a set $B$ exceeds this, then for any family of tests some $g\in B$ passes all of them outside a set of weight at most $\vartheta$. We say that $B$ \emph{selects} with tolerance $k$ and loss $\vartheta$ (\lean{Local/\allowbreak{}Select\allowbreak{}.lean}).

In the proof of Proposition~\ref{prop:local}, $A$ selects with tolerance $1$ and $\ball{A}{2}\cap H$, whose mass is controlled by Lemma~\ref{lem:sq}, selects with a larger tolerance $n_b$. This tolerance grows like $1/\theta$, because the index of $H$ involves all primes dividing $l$. In both cases the loss is $w(\mathcal{C})/(2(s+D+1))$, with $s$ the largest number of fixed arguments below.

\subsection{Scalars from conjugation}

\begin{lemma}\label{lem:cpoly}
For each factor $\g_i$ there are a multilinear polynomial $F$ in $s+1$ variables with integer coefficients, a tuple $W$ in $\mathcal{O}$ and an integer $\lambda$ such that for every tuple in $E$ the projection of the value of $F$ to $\End_{K_i}(\g_i)$ lies in $K_i$, and $e_\kappa F(W)$ has depth less than $\lambda$ for every component $\kappa$ of $\g_i$.
\end{lemma}

\begin{proof}
Take $F$ from Lemma~\ref{lem:central} for $n=\dim_{K_i}\g_i$. A $K_i$-basis of $\g_i$ embeds $\Mat_n(\Q)$ into $\End_{K_i}(\g_i)$, and the property extends by $K_i$-linearity. An integral multiple of a tuple with nonzero value gives $W$.
\end{proof}

\begin{lemma}[Contraction]\label{lem:contract}
Suppose $A$ selects with tolerance $1$ and loss $\vartheta$ and $\mathcal{C}$ lies in $\g_i$. There are $h_1,\dots,h_s\in A$ and $\mathcal{C}'\subset\mathcal{C}$ with $w(\mathcal{C})\le w(\mathcal{C}')+s\vartheta$ such that for each $\kappa\in\mathcal{C}'$ the linear map $\xi_\kappa(x)=e_\kappa F(x,\Ad h_1,\dots,\Ad h_s)$ takes a value of depth less than $\lambda+st_p$ at some integral $x\in E\otimes\Q_p$.
\end{lemma}

\begin{proof}
Start from $W$ and replace the arguments one at a time by $\Ad h_j$, selecting $h_j$ by the tests given by $F$ in the $j$-th argument.
\end{proof}

Write $\xi_\kappa(g)=\xi_\kappa(\Ad g)\in L_\kappa$. For $y\in H$ let $\mathfrak{F}_g(y)$ be the exact sum over $\sigma$ of the conjugates of $y^{c_\sigma}$ by the products of $g,h_1,\dots,h_s$ in the order $\sigma$. Then $\log_\kappa\mathfrak{F}_g(y)\equiv\Delta\,\xi_\kappa(g)\log_\kappa y\pmod{p^m\LL_\kappa}$.

An instance of this device on $\mathfrak{sl}_2$ appears in~\cite[note~V08, \S\S4--5]{Ye}.

\subsection{Carrier and directions}

\begin{lemma}\label{lem:dirs}
Suppose $B\subset H$ selects with tolerance $n_b$ and loss $\vartheta'$ and $A$ selects with tolerance $1$ and loss $\vartheta$. There are $b\in B$, $g_1,\dots,g_D\in A$ and $\mathcal{C}'\subset\mathcal{C}$ with $w(\mathcal{C})\le w(\mathcal{C}')+\vartheta'+D\vartheta$ such that for $\kappa\in\mathcal{C}'$ the depth $v$ of $\log_\kappa b$ is less than $(n_b+1)t_p$ and, with $x=p^{-v}\log_\kappa b$,
\[
p^{e}\LL_\kappa\subset\textstyle\sum_j\Z_p\,\Ad(g_j)x\qquad\text{for some }e\le 2Dt_p.
\]
\end{lemma}

\begin{proof}
Select $b$ by the test that $e_\kappa(\Ad b-1)$ is shallow. Keep a residual map $R$ on $\g_\kappa$, initially the identity, such that $p^ey-Ry$ lies in the $\Z_p$-span of the directions chosen so far. Select the next $g$ by the test $y\mapsto R(yx)$, which is admissible because $E\otimes\Q_p$ acts transitively on $\g_\kappa\setminus\{0\}$. Then subtract from $R$ its component along $R(\Ad(g)x)$ and rescale. Each step lowers the rank of $R$ and costs less than two units.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:local}}
Apply Lemmas~\ref{lem:contract} and~\ref{lem:dirs} in turn, keeping at least half the weight.

\emph{A progression.} Rescale each $\xi_\kappa$ by a power $p^{-j}$ so that its values are integral and some value is shallow. The mass of one joint class of scalars modulo $k$ units is at most $Ce^{-c'kw}$, where $w$ is the remaining weight, so the tuples $(\xi_\kappa(g))_\kappa$, $g\in A$, meet exponentially many classes. Apply Theorem~\ref{thm:sp} with $L=5$ and with the units multiplied by a fixed factor depending on $C_2$. On a subset of definite weight this gives a scalar $\tau_\kappa$ of exact depth $\sigma$ and, for each $z\in\Z$, a difference of two sums of $C_3$ products of $C_2$ scalars $\xi_\kappa(g)$ with $g\in A$, the same elements $g$ being used at all components, which is congruent to $z\tau_\kappa$ modulo $p^\beta$. Here $\beta-\sigma$ is at least a prescribed number of units (\lean{Local/\allowbreak{}Generate\allowbreak{}.lean}).

\emph{Realization.} Compose the maps $\mathfrak{F}_g$ along each product, starting from $b$, and combine the results, or their inverses, by $\mathfrak{S}$. This gives an element $y_z\in H$ of bounded length with $\log_\kappa y_z\equiv z\,\Delta^{C_2+1}p^{C_2j}\tau_\kappa\log_\kappa b$ modulo depth $o+\beta$, where $o=C_2j+v$.

\emph{A window.} The elements $\mathfrak{S}(g_1y_{z_1}g_1^{-1},\dots,g_Dy_{z_D}g_D^{-1})$ fill a window $[\alpha,o+\beta)$ on the remaining components, where $\alpha$ exceeds $o+\sigma+e$ by a fixed number of units. Since $\mathcal{C}$ is thin, the integers $z_j$ can be prescribed independently at all components by the Chinese remainder theorem.

\emph{Extension.} The conjugates $w_j=g_jbg_j^{-1}$ satisfy the generation hypothesis of Lemma~\ref{lem:shift}, because brackets with a spanning family generate. If $Y$ fills $[\alpha,e')$, then $Y\,\mathcal{T}(Y)$ fills $[\alpha,e'+v)$. After $3n_z$ rounds the window contains $[n_zt_p,3n_zt_p)$, and Lemma~\ref{lem:deepen} extends it to $m$.

One takes $n_a=2D+4$ and $T_0=3n_z$. The arithmetic of the depths is in \lean{Local/\allowbreak{}Fill\allowbreak{}.lean} and the choice of rates in \lean{Local/\allowbreak{}Main\allowbreak{}.lean}.

\section{Gluing components}\label{sec:glue}

We follow the plan of~\cite[\S\S2.1 and~6]{TZ}. A section of the covered part is examined on each new component and sorted into three cases by the dichotomy for almost homomorphisms. In each case we extract one element that is trivial on the covered components and shallow on many new ones. When the section is close to a nontrivial homomorphism, Tang and Zhang build a one-parameter subgroup and fill both factors with its conjugates~\cite[\S6.3]{TZ}. Here we linearize the homomorphism and break it by one conjugation.

\begin{proposition}\label{prop:deep}
For every adjoint model, the family of kernels $\Gam(q)$ has deep covering, and hence deep growth.
\end{proposition}

\subsection{Homomorphisms between components over one prime}
Fix a prime $p$, a set $\mathcal{Q}_p$ of components over $p$ and a component $\kappa$ over $p$. Let $\Lambda_z=\prod_{\lambda\in\mathcal{Q}_p}p^z\LL_\lambda$ with the group law in logarithmic coordinates.

\begin{lemma}\label{lem:classify}
Let $z,a\ge 16$, $a\le\rho$, $\ell\ge 1$ and $\rho+2\ell\le e$. Let $f\colon\Lambda_z\to p^a\LL_\kappa$ be a homomorphism modulo $p^e\LL_\kappa$. Then either $f(\Lambda_z)\subset p^\rho\LL_\kappa$, or there are $s$ with $a+\ell\le s<\rho+\ell$, a $\Q_p$-linear map $\Phi$ and $x_0\in\Lambda_{z+\ell}$ such that $\Phi(x_0)\notin p^{s+1}\LL_\kappa$ and $\Phi x\in p^s\LL_\kappa$, $\Phi x-f(x)\in p^{s+\ell}\LL_\kappa$ for all $x\in\Lambda_{z+\ell}$.
\end{lemma}

\begin{proof}
Since $f(p^\ell x)\equiv p^\ell f(x)$, the first alternative holds if $f(\Lambda_{z+\ell})\subset p^{\rho+\ell}\LL_\kappa$. Otherwise let $s$ be the least depth of a value of $f$ on $\Lambda_{z+\ell}$ and apply Lemma~\ref{lem:lin}.
\end{proof}

An element $y\in E\otimes\Q_p$ acts on $\Lambda_z$ componentwise. The \emph{mismatch} of $\Phi$ at $x_0$ is the linear map $\Phi_{x_0}(y)=y\,\Phi(x_0)-\Phi(yx_0)$.

\begin{lemma}\label{lem:mism}
If $\kappa\notin\mathcal{Q}_p$, $x_0\in\Lambda_z$ and $\Phi(x_0)\in\g_\kappa$, then $\Phi_{x_0}(p^ne_\kappa)=p^n\Phi(x_0)$.
\end{lemma}

\begin{proof}
The idempotent $e_\kappa$ acts as the identity on $\g_\kappa$ and as zero on $\Lambda_z$.
\end{proof}

Thus a nontrivial mismatch exists whatever the linear map $\Phi$ is, and $\Phi_{x_0}$ defines a test in the sense of Section~\ref{sec:local}.

\subsection{One seed}
Work in the system of Definition~\ref{def:cfg}. Suppose $\ball{A}{B}$ fills $[\zeta,m)$ on a set $\mathcal{Q}$, where $n_a\le\zeta\le T$. Let $G\subset H$ be the subgroup of elements of depth $\zeta t_p$ on $\mathcal{Q}$, let $K\subset G$ consist of the elements trivial on $\mathcal{Q}$, and let $\psi\colon G/K\to\ball{A}{B}$ be a section. For $x\in G/K$ and $g\in G$ put $\psi_x(g)=\psi(x)\psi(x^{-1}\bar g)$, where $\bar g$ is the image of $g$. Fix an exact-sum word with at least $2000$ arguments whose loss is at most $c$. Let $k\ge n_a$ and $k+6\le T$, and call an element \emph{shallow} at $\kappa$ if its depth there is less than $(k+6)t_p$.

\begin{lemma}\label{lem:seed}
Suppose $A$ selects with tolerance $1$ and $B'\subset G\cap\ball{A}{2}$ selects with tolerance $k$, both with loss $\vartheta\ge 0$. For every thin set $\mathcal{C}$ disjoint from $\mathcal{Q}$ there are $y\in K\cap\ball{A}{L}$, where $L$ is linear in $B$ with coefficients depending only on the exact-sum word, and $\mathcal{U}\subset\mathcal{C}$ with $w(\mathcal{U})\ge(w(\mathcal{C})/3-\vartheta)/4$ such that $y$ is shallow on $\mathcal{U}$.
\end{lemma}

\begin{proof}
For $\kappa\in\mathcal{C}$ over $p$, consider the image of $\psi$ at $\kappa$ modulo depth $(k+5)t_p$. Either at least $1/2000$ of the defects $\psi(x)\psi(x')\psi(xx')^{-1}$ have depth less than $(k+5)t_p$, or by Lemma~\ref{lem:ahom} the image agrees with a homomorphism $u_\kappa$ on more than $97.7\%$ of $G/K$. In the latter case $u_\kappa$ factors through the components $\mathcal{Q}_p$ of $\mathcal{Q}$ over $p$, since the other primes contribute a group of order prime to $p$, and $\psi_x(g)$ agrees with $u_\kappa(g)$ for most $x$. Apply Lemma~\ref{lem:classify} to $u_\kappa$ with $\rho=(k+1)t_p$ and $\ell=2t_p$. This sorts $\mathcal{C}$ into three parts. In the heaviest part we exhibit a finite family of candidates in $K$ such that at each component of the part at least a quarter of the candidates are shallow; averaging over the family gives $y$.

\emph{Many defects.} The candidates are the exact sums of random subsets of $2000$ random defects.

\emph{Deep homomorphism.} Select $g\in B'$ of depth less than $(k+1)t_p$ on most of the part. The candidates are $g\,\psi_x(g)^{-1}$.

\emph{Linearizable homomorphism.} Let $\Phi,x_0$ be as in Lemma~\ref{lem:classify}. Select $\gamma\in A$ passing the test $\Phi_{x_0}$, which is admissible by Lemma~\ref{lem:mism}, and let $h_0\in G$ realize all the vectors $x_0$ at once; this is possible because $\mathcal{C}$ is thin. The candidates are $\gamma\,\psi_x(h_0)\,\gamma^{-1}\psi_x(\gamma h_0\gamma^{-1})^{-1}$. When the four values of $\psi$ involved agree with $u_\kappa$, the logarithm at $\kappa$ is congruent to $\Phi_{x_0}(\Ad\gamma)$ (\lean{Gluing/\allowbreak{}Cases\allowbreak{}.lean}).
\end{proof}

\subsection{Rounds}

\begin{lemma}\label{lem:glue}
Let $k(\zeta)=(M+1)(\zeta+1)$ for a fixed integer $M$. There are nondecreasing depths $\zeta_0,\zeta_1,\dots$ in units, depending only on $n_a,n_z,\g$ and $M$, with the following property. Assume an exact-sum word with enough arguments and loss at most $c$. Suppose $A$ selects with tolerance $1$ and loss $\vartheta$, that $\ball{A}{2}\cap\Gam\bigl(\prod_p p^{\zeta t_p+c}\bigr)$ selects with tolerance $k(\zeta)$ and loss $\vartheta$ for $\zeta_0\le\zeta\le\zeta_I$, and that every set of components of weight more than $\Theta$ contains a thin subset of weight at least $c_1$ on which $\ball{A}{B_0}$ fills $[n_z,m)$. If $\zeta_I\le T$ and the total weight is less than $I(c_1/3-\vartheta)/4$, then a ball of radius depending only on these parameters fills $[\zeta_I,m)$ on a set $\mathcal{Q}$ whose complement has weight at most $(D+1)\vartheta+\Theta$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:dirs} once to all components, with a carrier of depth at least $\zeta_0$ units. The resulting conjugates define a common shift $\mathcal{T}$ as in Lemma~\ref{lem:shift} on a set $\mathcal{C}_0$; each application adds $\zeta_0$ units to the depth on $\mathcal{C}_0$. Start with $\mathcal{Q}=\emptyset$. While the weight of $\mathcal{C}_0\setminus\mathcal{Q}$ exceeds $\Theta$, take a thin subset $\mathcal{C}$ on which $[n_z,m)$ is filled and extract $y$ and $\mathcal{U}$ by Lemma~\ref{lem:seed}. Spread $y$ over $\mathcal{U}$ by Lemma~\ref{lem:spread}, using the set that fills $\mathcal{C}$. Shift the set filling $\mathcal{Q}$ until it is as deep on $\mathcal{U}$ as the top of the spread window, and multiply the two sets. Each round adds weight at least $(c_1/3-\vartheta)/4$ (\lean{Gluing/\allowbreak{}Round\allowbreak{}.lean}, \lean{Gluing/\allowbreak{}Glue\allowbreak{}.lean}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:deep}]
Given $\tau$, apply Proposition~\ref{prop:local} with $\theta=\tau/(8(r_0+1)^2)$ and measure weights in multiples of $\log q/T$. In this scale take $\Theta=\tau/8$; a set heavier than $\Theta$ has a class on which the local construction applies. Choose the number $I$ of rounds and then $T$ so large that $\zeta_I+1\le\tau T/2$. Lemma~\ref{lem:glue} leaves uncovered weight at most $\tau/4$. Let $l'$ be the exact divisor of $l$ supported on the primes all of whose components are covered, and $e=\prod_{p\mid l'}p^{\zeta_It_p+c}$. Summing over the components, the ball of Lemma~\ref{lem:glue} covers $\Gam(l')$ inside $\Gam(e)$ and $e\cdot l/l'\le q^\tau$ (\lean{Gluing/\allowbreak{}Cover\allowbreak{}.lean}, \lean{Gluing/\allowbreak{}Constants\allowbreak{}.lean}, \lean{Gluing/\allowbreak{}DeepCover\allowbreak{}.lean}).
\end{proof}

\section{Combining bounded and large exponents}\label{sec:ladder}

The combination follows Bourgain and Varj\'u~\cite[\S5]{BV}.

\begin{proposition}\label{prop:ladder}
Let $\Om$ be symmetric and let $K$ be a family of kernels with bounded growth and bounded commutator width at every $L$. If $K$ has deep growth, then it has growth. If $K$ has deep covering, then it has covering growth.
\end{proposition}

\begin{proof}
Given $\tau>0$, put $t=\tau/(2M+1)$ in the first case and $t=\tau/3$ in the second, and let $L_0$ be the threshold given by the deep hypothesis for $t$.

\emph{One rung.} Let $L\ge L_0$. Take $W$ and $p_0$ from bounded commutator width at $L$ and $\beta$ from bounded growth at $L$ with parameters $p_0$ and $t$. Choose $D\ge 2M/\beta$ and put $L'=\max(L,D)$. Write $q=sul$, where $s$, $u$ and $l$ collect the prime powers with exponents at most $L$, in $(L,L']$ and above $L'$, and suppose $u\le q^t$. Let $a=\prod_{p^m\exdiv l}p^{\lfloor m/D\rfloor}$. Then $[\Gam:K(a)]\le q^{\beta/2}$, so if $A$ is $(\beta/4,C)$-heavy, the set $A^2\cap K(a)$ is $(\beta,C)$-heavy by Lemma~\ref{lem:sq}. Bounded growth gives $s'\exdiv s$ with $s\le q^ts'$ such that a ball in this set covers $K(s')$. Replacing each element of the cover by a product of at most $W$ commutators of elements of the cover doubles the exponents at the primes of $l$. After $D+1$ rounds we have a set $Y\subset K(l)$ in a bounded ball that covers $K(s')$.

Let $B$ be the ball given by the deep hypothesis for $l$. In the first case $\abs{BY}_{K(q)}\ge[\Gam:K(s')]\,\abs{B}_{K(l)}\ge q^{-\tau}[\Gam:K(q)]$. In the second, $BY$ covers $K(s'l')$ inside $K(e)$ and $e\,q/(s'l')\le q^{3t}$.

\emph{The ladder.} Iterate the construction from $L_0$ to obtain $L_0\le L_1\le\dots\le L_{R+1}$, where $Rt\ge 1$. Since $(R+1)t>1$, for every $q$ some interval $(L_i,L_{i+1}]$ carries a part of $q$ of size at most $q^t$. Take the minimum of the $\varepsilon$ and the maximum of the $C$ over these rungs (\lean{Shared/\allowbreak{}Ladder\allowbreak{}.lean}, \lean{Shared/\allowbreak{}CoverLadder\allowbreak{}.lean}).
\end{proof}

\begin{corollary}\label{cor:grows}
If $\Gam$ has an adjoint model linked to the given embedding, then $\Gam$ has super-approximation.
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:bounded}, \ref{prop:deep} and~\ref{prop:ladder} the family $\Gam(q)$ has growth. Proposition~\ref{prop:mult} and Corollary~\ref{cor:lift} conclude.
\end{proof}

Combined with Proposition~\ref{prop:setup} and Lemma~\ref{lem:transfer}, this gives super-approximation when $\Gz$ is semisimple. The remaining sections treat general perfect groups.

\section{The affine model}\label{sec:aff}

For the rest of the paper $\Gz$ is perfect. Following~\cite[\S\S2.3 and~3.2]{SG19}, we first work modulo the derived group of the unipotent radical. Instead of passing to a simply connected cover, we use a concrete affine representation and keep track of bounded central kernels.

\subsection{Definition}

\begin{definition}\label{def:aff}
An \emph{affine model} for $\Gam$ is an adjoint model together with a space $V=\Q^n$, $n\ge 1$, a representation $f\colon\g\to\Mat_n(\Q)$ preserving $\Z^n$, and a homomorphism $g\mapsto(\sigma(g),v(g))$ from $\Gam$ to $\GL_n(\Zs)\ltimes\Zs^n$, so that $v(gh)=v(g)+\sigma(g)v(h)$, with the following properties. Let $E_f$ be the non-unital algebra generated by $f(\g)$.
\begin{enumerate}
\item The Casimir operator $\Omega_f=\sum_{i,j}(\mathrm{Kill}^{-1})_{ij}f(e_i)f(e_j)$ is invertible. The identity lies in $E_f$, products of one fixed length span $E_f$, and the trace form is nondegenerate on $E_f$.
\item Each $\sigma(g)$ lies in $E_f$ and $\sigma(g)f(x)=f(\Ad(g)x)\sigma(g)$. The closure of the image in block form is connected and perfect, and the pairs $(\sigma(g)-1,v(g))$ span $E_f\times V$.
\item If $\Ad g-1$ and $\sigma(g)-1$ have depth $16$, then $\log\Ad g=\ad x$ and $\log\sigma(g)=f(x)$ for some $x\in\g\otimes\Q_p$.
\item Let $K_H(q)=\{g\in\Gam(q):\sigma(g)\equiv 1\pmod q\}$ and $K_A(q)=\{g\in K_H(q):v(g)\equiv 0\pmod q\}$. There are a modulus $c$ and a bound $B$ such that for $p\mid c$ one has $\Gam=K_H(p^{16})$ and $\Gam(p^{j+v_p(c)})\subset K_H(p^j)$, while for $p\nmid c$ the pair $K_H(p^j)\subset\Gam(p^j)$ satisfies the four conditions of Definition~\ref{def:linked}.
\end{enumerate}
\end{definition}

We call $\Gam/K_H(q)$ the \emph{Levi reduction} and an element of $K_H(q)$ a \emph{pure vector} modulo $q$. Both $K_H$ and $K_A$ are families of kernels.

\subsection{Construction}
Let $\mathfrak{l}\subset\Mat_d(\Q)$ be the rational Lie algebra of $\Gam$, assuming $\Gc=\Gz$. It is perfect: products of commutators with fixed second arguments have differentials in $[\mathfrak{l},\mathfrak{l}]$, so the dimension of their images is at most $\dim[\mathfrak{l},\mathfrak{l}]$ (\lean{Algebraic/\allowbreak{}PerfLie\allowbreak{}.lean}).

\begin{definition}\label{def:afflink}
An affine model is \emph{linked} to the given embedding through linear maps $\pi\colon\Mat_d(\Q)\to\g$ and $\varphi\colon\Mat_d(\Q)\to V$ when the following hold. The closure $\Gc$ is connected and perfect. The map $\pi$ restricts to a surjective equivariant Lie homomorphism $\mathfrak{l}\to\g$ whose kernel $\rr$ generates a nilpotent associative algebra. The map $\varphi$ induces an equivariant isomorphism $\rr/[\rr,\rr]\cong V$ compatible with $f\circ\pi$. For deep $g$, $\pi(\log g)$ and $\varphi(\log g)$ are the components of the logarithms of $\Ad g$ and of the affine image. For $p\mid c$ every $g-1$ has depth $16$. There are fixed $B_0\ge 1$ and $e$ such that $g^{B_0p^e}-1$ has depth $16$ for all $g\in K_H(p)$. Finally, for some fixed $B'$ and each $p\nmid c$ there is a normal subgroup $P_p\subset\Gam(p)$ whose elements have $p$-power order modulo $p$, such that $P_p\subset\Gam(p)$ satisfies the first three conditions of Definition~\ref{def:linked} with bound $B'$.
\end{definition}

\begin{proposition}\label{prop:affbuild}
If $\Gam$ is infinite and $\Gz$ is perfect, some finite index subgroup of $\Gam$ has either a linked adjoint model or a linked affine model.
\end{proposition}

\begin{proof}
Replace $\Gam$ by $\Gam\cap\Gz$. A composition series of $\Q^d$ under $\mathfrak{l}$ gives a semisimplification $\delta$, multiplicative on the matrices preserving the flag, with nilpotent kernel. Since $\mathfrak{l}$ is perfect, $\delta(\mathfrak{l})$ has no nonzero abelian ideal: brackets of elements of such an ideal with $\mathfrak{l}$ are nilpotent by Jacobson's lemma, and a commuting stable family of nilpotent elements vanishes on each irreducible block (\lean{AffineBuild/\allowbreak{}Flag\allowbreak{}.lean}). Let $\rr=\ker\delta\cap\mathfrak{l}$. If $\rr=0$, the construction of Proposition~\ref{prop:setup} applies.

Otherwise consider the homomorphism $g\mapsto\operatorname{diag}(\delta(g),\Ad(g)|_{\rr/[\rr,\rr]})$. Its image has semisimple Lie algebra, which we take as $\g$, and the second block gives $f$. All homomorphisms used here are given by rational polynomials, so their images have connected perfect closure and their differentials compute logarithms (\lean{AffineBuild/\allowbreak{}Hom\allowbreak{}.lean}, \lean{AffineBuild/\allowbreak{}Quotient\allowbreak{}.lean}).

Perfectness gives $\rr=[\mathfrak{l},\rr]$, so $V=\rr/[\rr,\rr]$ has no invariants. By Weyl's theorem and the positivity of the trace of the Casimir operator, $\Omega_f$ is invertible and condition~(1) holds (\lean{LieAlgebra/\allowbreak{}}, \lean{AffineBuild/\allowbreak{}Representation\allowbreak{}.lean}).

Whitehead's second lemma gives a section $s\colon\g\to\mathfrak{l}$ of $\pi$ that is a homomorphism modulo $[\rr,\rr]$. Let $\varphi$ be the projection along $s(\g)$ and $\sigma(g)=\Ad(g)|_V$. The displacement $\varphi(\Ad(g)s(x))$ is a Lie cocycle, so by Whitehead's first lemma there is a unique $v(g)$ with
\[
\varphi(\Ad(g)x)=\sigma(g)\varphi(x)-f(\pi(\Ad(g)x))\,v(g)\qquad(x\in\mathfrak{l}).
\]
Contracting against the Casimir tensor gives the explicit formula $v(g)=\Omega_f^{-1}\sum_i f(e_i)\sigma(g)\varphi(\Ad(g^{-1})s(e^i))$, where $(e^i)$ is the dual basis. Hence $v$ is polynomial in $g$ (\lean{AffineBuild/\allowbreak{}Tau\allowbreak{}.lean}).

To see that the span $W$ of the pairs $(\sigma(g)-1,v(g))$ is $E_f\times V$, note that $W$ projects onto $E_f$ and let $W_0=W\cap(\{0\}\times V)$. If $(1,w_0)\in W$, then $v(g)-(\sigma(g)-1)w_0\in W_0$. The span of the operators $\Ad g-1$ contains $\ad\mathfrak{l}$. Applying this to an element of $\rr$ shows $f(x)w\in W_0$ for all $x,w$, so $W_0=V$ (\lean{AffineBuild/\allowbreak{}Vectors\allowbreak{}.lean}).

A polynomial homomorphism is $\Zs$-valued on a finite index subgroup. The comparison of Proposition~\ref{prop:setup} between the reductive quotient and its adjoint image yields $c$, $B$ and a suitable subgroup. The subgroup $P_p$ consists of the elements of $\Gam(p)$ whose reductive image is trivial modulo $p$; for large $p$ such elements are unipotent modulo $p$ (\lean{AffineBuild/\allowbreak{}}).
\end{proof}

\subsection{Cocycles modulo large primes}

\begin{proposition}\label{prop:cocycle}
For every affine model and all large primes $p\nmid q_0$ the following holds. Let $N\subset\F_p^n$ be invariant under $\sigma(\Gam)$ and let $z\colon\Gam\to\F_p^n$ satisfy $z(K_H(p))\subset N$ and $z(gh)-z(g)-\sigma(g)z(h)\in N$. Then there is $w\in\F_p^n$ with $z(g)-(\sigma(g)-1)w\in N$ for all $g$.
\end{proposition}

\begin{proof}
Work in an ultraproduct of prime fields. Let $G$ be the graph of $z$, consisting of the block matrices $(\Ad g,\sigma(g),u)$ with $u-z(g)\in N$. A unipotent element of $E_f$ acting on $f(\g)$ as $\exp(\ad x)$ equals $\exp f(x)$, so the logarithms of the unipotent elements of $G$ lie in the semidirect product $\g\ltimes V$. Their span $\mathfrak{s}$ is a Lie subalgebra stable under $G$. Lifting unipotent elements of the adjoint reduction through the central kernel by the power $B!$ shows that $\mathfrak{s}$ projects onto $\g$. Since $\abs{G}=O(p^{D+\dim N})$, counting products of one-parameter groups as in Proposition~\ref{prop:nori} gives $\mathfrak{s}\cap V=N$. Thus $\mathfrak{s}$ is the graph of a Lie cocycle modulo $N$, which by Whitehead's lemma is $x\mapsto f(x)w$. Every element of $G$ normalizes this graph, and since $V/N$ has no invariants this forces $u\equiv(\sigma(g)-1)w$ (\lean{Cocycles/\allowbreak{}}).
\end{proof}

\subsection{Bounded exponents}

\begin{corollary}\label{cor:vecsel}
In an affine model, the conclusion of Corollary~\ref{cor:sel} holds for the events $p^{e_p}\mid\ell_p(\sigma(g)-1,v(g))-b_p$, where each $\ell_p$ is an integral linear form on $(E_f\cap\Mat_n(\Z))\times\Z^n$ that is primitive modulo $p$ and $b_p\in\Z$.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:sel} to the orbit of $(1,0,1)$ in $E_f\times V\times\Q$ under $(y,w,t)\mapsto(\sigma(g)y,\sigma(g)w+tv(g),t)$.
\end{proof}

\begin{proposition}\label{prop:affbounded}
For every affine model and every $L$, the family $K_A$ has bounded growth at $L$ and bounded commutator width at $L$.
\end{proposition}

This is the counterpart of~\cite[\S4.4]{SG19}.

\begin{proof}
Let $I$ be a set of large primes and $Q=(\prod_I p)^L$, and suppose a bounded ball covers $\Gam(Q)$.

\emph{The Levi reduction.} Bounded commutator width passes to a perfect central extension with kernel of size at most $B$, since the set of elements of the kernel reached by products of commutators stabilizes after $B$ steps. Replacing elements of the cover by products of commutators gives a cover of $K_H(Q)$. The same device gives the Chinese remainder theorem for $K_H$.

\emph{Cocycles on layers.} For large $p$, if $g\in K_H(p^j)$ and $\Ad g\equiv 1+p^j\ad x$, then $\sigma(g)\equiv 1+p^jf(x)\pmod{p^{j+1}}$; this follows from condition~(3) applied to $g^{p^{16}}$. A cocycle modulo $p$ vanishing on $K_H(p^L)$ vanishes on the layers $j\ge 2$, which are generated by commutators. Applying Proposition~\ref{prop:cocycle} modulo its image on $K_H(p)$ and subtracting the coboundary, one obtains a cocycle whose kernel covers $K_H(p)$. By Lemma~\ref{lem:layers} the kernel is everything. In particular every vector modulo $p$ is attained on $K_H(p^L)$.

\emph{Seeds.} Let $s$ be a section of $\Gam/K_H(Q)$ in the cover and $W_p\subset\F_p^n$ the invariant subspace generated by the seeds chosen so far. At each $p$ with $W_p\ne\F_p^n$, either at least $1/2000$ of the defects of $s$ leave $W_p$, or $s$ mostly agrees with a homomorphism modulo $W_p$. In the second case that homomorphism is given by a coboundary $g\mapsto(\sigma(g)-1)w$, and a primitive form $\ell_p$ detects whether $v(g)-(\sigma(g)-1)w\notin W_p$. The next seed is either a random subsum of defects or $g\,(s(x)s(x^{-1}\bar g))^{-1}$ for some $g\in A$ selected by Corollary~\ref{cor:vecsel}. After boundedly many rounds $W_p=\F_p^n$ at most primes.

\emph{Filling.} The Levi reduction modulo $p$ is quasirandom by Lemma~\ref{lem:quasi}, so the vectors modulo $p$ are filled as in Section~\ref{sec:bounded}. Commutators of these vectors with elements of $K_H(p^j)$ fill the $j$-th layer of vectors. Multiplying the cover of $K_H(Q)$ by the vectors covers $K_A$ at most primes. For commutator width, each vector is a bounded sum of commutators $[h_k,u_k]$ with fixed $h_k$ and pure vectors $u_k$ (\lean{BoundedAffine/\allowbreak{}}).
\end{proof}

\section{Cocycles on deep congruence subgroups}\label{sec:cocycle}

In this section and the next, $\Gam$ carries an affine model. For $g\in K_H(p^{16})$ let $x(g)\in\g\otimes\Q_p$ be determined by $\log\Ad g=\ad x(g)$. Write $\Lambda_a=p^a\Z_p^n$ for $a\in\Z$ and $\partial u(g)=(\sigma(g)-1)u$.

\subsection{Normalized data}
Fix rational data: elements $z_j\in\g$ such that $\sum_j[z_j,\g]=\g$, and tuples $t_{j,1},\dots,t_{j,R}$ in $\g$ such that $E_f=\sum_j f(\g)W_j$, where $W_j=f(t_{j,1})\cdots f(t_{j,R})$. Let $(e^i)$ be the basis dual to $(e_i)$ for the Killing form. There is $\kappa\ge 16$ such that at every prime $p\nmid q_0$ all denominators of these data, of $(e^i)$, of $\Omega_f^{-1}$ and of the inverse of $\ad$ are absorbed by a factor $p^\kappa$. After rescaling, the data are integral and (\lean{Affine/\allowbreak{}Data\allowbreak{}.lean})
\begin{enumerate}
\item $x(g)$ has depth $a-\kappa$ if $g\in K_H(p^a)$ and $a\ge\kappa$;
\item every $x$ of depth $i$ satisfies $p^\kappa x=\sum_j[z_j,y_j]$ with $y_j$ of depth $i$, and every $A\in E_f\otimes\Q_p$ of depth $i$ satisfies $p^\kappa A=\sum_j f(y_j)W_j$ with $y_j$ of depth $i$;
\item for $\Omega'=\sum_i f(e_i)f(e^i)$ there is an integral $\Omega''\in E_f\otimes\Q_p$ with $\Omega''\Omega'=p^\kappa$.
\end{enumerate}
An \emph{open module} is an additive subgroup $N\subset\Q_p^n$ containing some $\Lambda_T$ and stable under the integral elements of $E_f\otimes\Q_p$.

\begin{lemma}\label{lem:contractid}
For every linear map $\Delta\colon\g\to V$ and every $z\in\g$,
\[
\Omega_f\Delta(z)-f(z)\sum_i f(e_i)\Delta(e^i)=\sum_i f(e_i)\bigl(\Delta[z,e^i]-f(z)\Delta(e^i)+f(e^i)\Delta(z)\bigr).
\]
\end{lemma}

\begin{proof}
Expand and use the invariance of the Casimir tensor: $\sum_i[z,e_i]\otimes e^i+\sum_i e_i\otimes[z,e^i]=0$.
\end{proof}

\subsection{Approximate coboundaries}
A map $c\colon\Gam\to\Q_p^n$ is a \emph{cocycle modulo $N$} on a subgroup $H$ if $c(gh)-c(g)-\sigma(g)c(h)\in N$ for $g,h\in H$. Modulo $N$ one has
\begin{equation}\label{eq:comm}
c([g,h])\equiv(1-\sigma(ghg^{-1}))c(g)+(\sigma(g)-\sigma([g,h]))c(h).
\end{equation}

\begin{lemma}\label{lem:cob}
Let $4\kappa\le l\le b$, $8\kappa\le b$ and $3b\le m$. Let $H\subset K_H(p^l)$ be a subgroup such that every $x$ of depth $l$ is congruent modulo $p^m$ to $x(g)$ for some $g\in H$. Let $N$ be an open module and $c$ a cocycle modulo $N$ on $H$ with $c(H)\subset N+\Lambda_0$ and $c(H\cap K_H(p^m))\subset N$. Then there is $u\in\Lambda_{-l-\kappa}$ such that for all $g\in H$
\[
p^{4b+2\kappa}\bigl(c(g)-\partial u(g)\bigr)\in N+\Lambda_{5b-l-4\kappa}.
\]
\end{lemma}

In other words, $c$ agrees with a coboundary up to an error of depth about $b-l$.

\begin{proof}
For integral $z$ and $a\ge l$ let $g_a(z)\in H$ have $x(g_a(z))\equiv p^az\pmod{p^m}$, and put $c_a(z)=c(g_a(z))$. Since $c(g^{p^t})\equiv p^tc(g)$ to first order, $c_a(z)\in N+\Lambda_{a-l}$. Put $\epsilon=3b-l-4\kappa$ and write $\approx$ for congruence modulo $N+\Lambda_\epsilon$.

\emph{An approximate derivation.} We have $c_{2b}(z)\approx p^bc_b(z)$, and $c_{2b}$ is additive up to $\approx$. Applying~\eqref{eq:comm} to $g=g_b(z)$ and $h=g_b(y)$, whose commutator represents $p^{2b}[z,y]$, gives
\[
c_{2b}([z,y])\approx f(z)c_{2b}(y)-f(y)c_{2b}(z).
\]
Hence $c_{2b}\approx\Delta$ for a linear map $\Delta$ with values of depth $2b-l$ on integral vectors.

\emph{Contraction.} Let $w=\Omega''\sum_i f(e_i)\Delta(e^i)$. By Lemma~\ref{lem:contractid} for the rescaled data, $p^\kappa c_{2b}(z)\approx f(z)w$.

\emph{Transfer to all of $H$.} The cocycle $c'=p^{2b+\kappa}c-\partial w$ takes values in $N+\Lambda_{2b}$, and $c'(g)\in N'=N+\Lambda_{2b+\epsilon}$ whenever $x(g)$ has depth $2b$. For arbitrary $g\in H$ let $k=g_{2b}(e^i)$ and $h=g^{-1}kg$. Both $h$ and $[g,h]$ have depth $2b$, so~\eqref{eq:comm} gives $(\sigma(k)-1)c'(g)\in N'$ and thus $p^{2b}f(e^i)c'(g)\in N'$. Applying $f(e_i)$, summing and applying $\Omega''$ yields $p^{2b+\kappa}c'(g)\in N'$. Take $u=p^{-2b-\kappa}w$ (\lean{Affine/\allowbreak{}Coboundary\allowbreak{}.lean}).
\end{proof}

\subsection{Filling and cleaning}
For integral vectors $w_i$ let $\langle w\rangle_m=\sum_i\mathcal{O}_fw_i+\Lambda_m$, where $\mathcal{O}_f$ is the ring of integral elements of $E_f\otimes\Q_p$. If $u\in K_H(p^m)$, then $[h,u]$ is the pure vector $(\sigma(h)-1)v(u)$ modulo $p^m$.

\begin{lemma}[Filling]\label{lem:vfill}
Let $w_i\in\Lambda_0$ with $\Lambda_s\subset\langle w\rangle_m$, let $\beta\ge\kappa+s+2$ and $2\beta\le m$, and let $h_{j,r}$ have logarithm $p^\beta t_{j,r}$ modulo $p^m$. For every $x\in\Lambda_{(R+1)\beta+\kappa+s}$ there are $y_{ij}$ of depth $\beta$ such that, whenever $k_{ij}$ has logarithm $y_{ij}$ and $u_i$ is the pure vector $w_i$ modulo $p^m$, the element $\prod_{i,j}[k_{ij},[h_{j,1},[\dots,[h_{j,R},u_i]\dots]]]$ is the pure vector $x$ modulo $p^m$.
\end{lemma}

\begin{proof}
The vector of this product is $\Psi(y)=\sum_{i,j}(\exp f(y_{ij})-1)Z_jw_i$ with $Z_j\equiv p^{R\beta}W_j$. Its linearization maps tuples of depth $c$ onto $\Lambda_{c+R\beta+\kappa+s}$ modulo deeper terms. Since $\beta\ge\kappa+s+2$, the nonlinear error is deeper than the gain, and successive approximation gives $y$.
\end{proof}

This replaces the quantitative open mapping argument of~\cite[\S5.2]{SG19}.

\begin{lemma}[Cleaning]\label{lem:clean}
Let $3\kappa+\delta\le\gamma\le m$ and $m\le 2\gamma+n_0\delta+\kappa$, and let $Y\subset\Gam$ realize every logarithm of depth $\gamma$ modulo $p^m$. For every $x$ of depth $2\gamma+\kappa$ there is a product $g$ of $n_0$ elements of the form $\prod_j[c_j,k_j]$, with $c_j,k_j\in Y$, such that $g\in K_H(p^{2\gamma})$, $v(g)\in\Lambda_\gamma$ and $x(g)\equiv x\pmod{p^m}$.
\end{lemma}

\begin{proof}
Take $c_j$ with logarithm $p^\gamma z_j$. If $x-x(g)$ has depth $\eta+\gamma+\kappa$, choose $k_j$ of depth $\eta$ correcting the error. Commutators of elements of $K_H(p^\gamma)$ have vectors in $\Lambda_\gamma$, and each step gains $\delta$ digits.
\end{proof}

Both constructions use the same words at every prime, so they apply simultaneously over a finite set of primes (\lean{Affine/\allowbreak{}Board\allowbreak{}.lean}).

\section{Extraction of vectors}\label{sec:extract}

The dichotomy between defects of a section and closeness to a coboundary, applied over many primes at once, is the plan sketched for $\ASL_2$ in~\cite[\S8]{TZ}. There one vector suffices at each prime. For a general module $V$ we iterate the extraction, as Salehi Golsefidy does at a single prime~\cite[Lemma~48, \S5.4]{SG19}, measuring progress by the size of the module generated by the vectors found so far.

\begin{proposition}\label{prop:affdeep}
For every affine model, the family $K_A$ has deep covering.
\end{proposition}

\subsection{A section of the Levi factor}

\begin{lemma}\label{lem:levsec}
There is $c_0$ with the following property. Let $I$ be a finite set of primes not dividing $q_0$, let $e_0,l'$ be moduli, and let $e_p+c_0\le m_p$, $v_p(e_0)\le e_p$, $p^{m_p+\kappa+16}\mid l'$ for $p\in I$. If $\ball{A}{C}$ covers $\Gam(l')$ inside $\Gam(e_0)$, then for every family of vectors $x_p\in\g\otimes\Q_p$ of depth $e_p+c_0$ some $y\in\ball{A}{B!\,C}$ lies in $K_H(p^{16})$ and satisfies $x(y)\equiv x_p\pmod{p^{m_p}}$ for all $p\in I$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:open} some $g\in\Gam(e_0)$ realizes the logarithms $x_p/B!$. Choose $y_0$ in the cover congruent to $g$ and put $y=y_0^{B!}$. The power removes the central kernel, so $y\in K_H(p^{16})$.
\end{proof}

\subsection{Iterative extraction}
Fix a finite set $I$ of primes and integers $4\kappa\le l_p\le k_p$, $8\kappa\le k_p$, $20k_p\le m_p$. Let $H=K_H(\prod_I p^{l_p})$ and $K=K_H(\prod_I p^{m_p})$, and give $p$ the weight $w_p=k_p\log p$. For a tuple $u$ of elements of $K$ let $N_p(u)=\langle v(u_j)\rangle_{19k_p+1}$ and $N_p'(u)=\{x:p^{k_p}x\in N_p(u)\}$. The tuple \emph{generates} at $p$ if $\Lambda_{19k_p}\subset N_p(u)$. An element $g\in K$ \emph{makes progress} at $p$ if $v(g)\notin N_p'(u)$. We say that $S\subset H$ \emph{selects} with loss $\vartheta$ if for all primitive forms $\ell_p$ as in Corollary~\ref{cor:vecsel} some $g\in S$ satisfies $p^{k_p}\mid\ell_p(\sigma(g)-1,v(g))$ only on primes of total weight at most $\vartheta$.

\begin{lemma}\label{lem:xseeds}
Suppose that $H$ realizes every logarithm of depth $l_p$ modulo $p^{m_p}$ at each $p\in I$, that $\ball{A}{C}$ covers $K$ inside $H$, and that $S\subset H\cap\ball{A}{C}$ selects with loss $\theta/2$, where $\theta>0$. If $320n\sum_{p\in I}w_p<T\theta$, there is a tuple of at most $T$ elements of $K\cap\ball{A}{6005C}$ such that the primes at which it does not generate have total weight at most $\theta$.
\end{lemma}

\begin{proof}
Let $s\colon H/K\to\ball{A}{C}$ be a section. Measure progress at $p$ by $\Phi_p(u)=\log\abs{(N_p(u)\cap\Lambda_0)/\Lambda_{19k_p+1}}\le 20nw_p$. Adding an element that makes progress increases $\Phi_p$ by at least $w_p$.

\emph{Dichotomy.} Suppose $u$ does not generate at $p$. Apply Lemma~\ref{lem:ahom} to the image of $s$ modulo the subgroup of $K_H(p^{m_p})$ consisting of elements with vector in $N_p'(u)$. Either at least $1/2000$ of the defects make progress, or $s$ mostly agrees with a homomorphic section $h$. The image of $K_H(p^{m_p})$ in $H/K$ has exponent prime to $p$, so $h$ is trivial there. Thus $g\mapsto v(h(g))$ is a cocycle modulo $N_p'(u)$ on $H$, and Lemma~\ref{lem:cob} applies with $b=4k_p$. This gives $u_0$ with $p^{18k_p}(v(h(g))-\partial u_0(g))\in N_p(u)$. Since $\Lambda_{19k_p}\not\subset N_p(u)$, some primitive integral form $a$ on $\Z^n$ vanishes modulo $p^{19k_p+1}$ on $N_p(u)\cap\Lambda_0$. Normalizing the form $(y,x)\mapsto a\cdot(p^{2k_p}x-y\,(p^{2k_p}u_0))$ gives a primitive form $\ell_p$ such that $p^{k_p}\mid\ell_p(\sigma(g)-1,v(g))$ whenever $v(g)-v(h(g))\in N_p'(u)$. Hence if $g$ avoids this congruence, then $g\,(s(x)s(x^{-1}\bar g))^{-1}$ makes progress for at least half of the $x\in H/K$ (\lean{Extraction/\allowbreak{}Local\allowbreak{}.lean}).

\emph{One step.} Let $U$ be the set of primes where $u$ does not generate, split into $U_1$ and $U_2$ according to the dichotomy. If $w(U_1)\ge w(U_2)-\theta/2$, take a random subsum of $2000$ random defects. Otherwise select $g\in S$ and take $g\,(s(x)s(x^{-1}\bar g))^{-1}$. In both cases averaging yields an element making progress on weight at least $(w(U)-\theta/2)/8$.

\emph{Iteration.} While $w(U)>\theta$, each step increases $\sum_p\Phi_p$ by at least $\theta/16$ (\lean{Extraction/\allowbreak{}Abstract\allowbreak{}.lean}).
\end{proof}

\subsection{Covering}
Put $\gamma_p=(20R+39)k_p+\kappa$ and $\delta_p=2\gamma_p+2\kappa\le(40R+82)k_p$.

\begin{lemma}\label{lem:xcore}
In the setting of Lemma~\ref{lem:xseeds}, suppose that $\ball{A}{C}$ realizes every family of logarithms of depth $l_p-\kappa$ modulo $p^{m_p}$, and that $\delta_p\le m_p\le n_0k_p$. Then there is $I'\subset I$ with $w(I\setminus I')\le\theta$ such that a ball whose radius depends only on $T$, $C$, $n_0$ and the fixed data covers $K_A(\prod_{I'}p^{m_p})$ inside $K_A(\prod_{I'}p^{\delta_p})$.
\end{lemma}

\begin{proof}
Extract seeds $u$ by Lemma~\ref{lem:xseeds} and let $I'$ be the set where they generate. By Nakayama's lemma $\Lambda_{19k_p}\subset\langle v(u_j)\rangle_{m_p}$. Given $g$ in the subgroup to be covered, Lemma~\ref{lem:clean} with $\gamma=\gamma_p$, step $k_p$ and $n_0$ steps gives $c$ with $x(c)\equiv x(g)$ and $v(c)\in\Lambda_{\gamma_p}$. Lemma~\ref{lem:vfill} with $\beta=20k_p$ and $s=19k_p$ gives a pure vector $h$ equal to $v(g)-v(c)$. Then $hc\equiv g$ modulo $K_A$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:affdeep}]
Given $\tau$, choose $D_1\ge 4(40R+82)/\tau$ and apply Corollary~\ref{cor:vecsel} with $\vartheta=\tau/(16D_1)$, obtaining $c>0$. Choose $D_2\ge 2(D^2+n^2)/c$. For $m_p=v_p(l)$ put $k_p=\lfloor m_p/D_1\rfloor$ and $l_p=\lfloor k_p/D_2\rfloor$.

Apply Proposition~\ref{prop:deep} to the modulus $q^2$ and its divisor $l^2$, with a small loss parameter. The square leaves room for the extra precision required in Lemma~\ref{lem:levsec}. Write $e_0$ for the resulting modulus $e$, keep the primes $p$ at which the cover is available and $4v_p(e_0)\le l_p$, and build the section by Lemma~\ref{lem:levsec}. The index of $H$ is at most $q^{c/2}$, so for small $\varepsilon$ Lemma~\ref{lem:sq} shows that $S=A^2\cap H$ selects with loss $\vartheta\log q$. Lemma~\ref{lem:xcore} with $\theta=2\vartheta\log q$ and $n_0=2D_1$ gives the cover. Each of the three losses, from discarded primes in the two stages and from the depths $\delta_p$, is at most $\frac\tau4\log q$ (\lean{Extraction/\allowbreak{}Main\allowbreak{}.lean}).
\end{proof}

\begin{corollary}\label{cor:covers}
For every affine model, the family $K_A$ has covering growth.
\end{corollary}

\begin{proof}
Combine Propositions~\ref{prop:affbounded}, \ref{prop:affdeep} and~\ref{prop:ladder}.
\end{proof}

\section{Return to the given embedding}\label{sec:return}

Throughout this section $\Gam$ carries a linked affine model. Let $O(q)=\{g\in\Gam:g\equiv 1\pmod q\}$ be the congruence kernels in the given embedding, and let $\rr_0=\rr$, $\rr_{i+1}=[\rr_i,\rr]$ be the lower central series of the radical, with $\rr_R=0$ for some fixed $R\ge 1$. We follow the plan of~\cite[\S\S2.7 and~3.2]{SG19}.

\subsection{Openness}

\begin{proposition}\label{prop:perfopen}
There are $a\ge 16$ and $s$ such that for every prime $p\nmid q_0$ the following hold.
\begin{enumerate}
\item If $g\in O(p^a)$, then $\log g\in\mathfrak{l}\otimes\Q_p$. Conversely, for every $x\in\mathfrak{l}\otimes\Q_p$ of depth $a$ and every $T$ some $g\in O(p^a)$ satisfies $g\equiv\exp x\pmod{p^T}$.
\item $[O(p^i),O(p^j)]\subset O(p^{i+j})$ and $g^p\in O(p^{j+1})$ for $g\in O(p^j)$, $i,j\ge 1$.
\item If $j\ge a$ and $h\in O(p^{j+1})$, some $g\in O(p^j)$ satisfies $g^p\equiv h\pmod{p^{j+2}}$.
\item If $i,j\ge a$, then $O(p^{i+j+s})\subset[O(p^i),O(p^j)]\,O(p^n)$ for every $n$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a subgroup $H\subset\Gam$ and $b$ large, the integral $x\in\mathfrak{l}\otimes\Q_p$ for which $p^bx$ is approximately the logarithm of an element of $H\cap O(p^b)$ form a lattice $\mathcal{R}_b(H)$. Brackets map $\mathcal{R}_b(H)\times\mathcal{R}_{b'}(H')$ into $\mathcal{R}_{b+b'}([H,H'])$. All losses below are independent of $p$.

By Proposition~\ref{prop:open} and a power of bounded $p$-adic valuation, $\mathcal{R}_b(\Gam)$ contains lifts $X_i$ of $p^le_i$ for fixed $l$. For any family of lifts $X=(X_i)$ of the basis $(e_i)$, $g\in\Gam$ and an index $i$, the displacement $\Ad(g)X_i-X_i-\sum_k((\Ad(g)-1)e_i)_kX_k$ lies in $\rr$. We claim that for each $w\in\rr$ a fixed rational combination of such displacements equals $w$ modulo $\rr_1$ for every choice of lifts. Indeed $\rr=[\mathfrak{l},\rr]$, because Whitehead's second lemma splits the central extension $\mathfrak{l}/[\mathfrak{l},\rr]\to\g$. For $w\in\rr$ the operator $\ad w$ is a combination of operators $\Ad g-1$, and the corresponding combination of displacements of $X_i$ is $[w,X_i]$, which is independent of the lift modulo $\rr_1$ (\lean{Perfect/\allowbreak{}Radical\allowbreak{}.lean}).

Thus $\mathcal{R}_b(\Gam)$ approximates $\rr$ modulo $\rr_1$ with fixed loss. Brackets fill the lower layers in $\mathcal{R}_{kb}(\Gam)$ for some fixed $k$, and successive approximation gives~(1) and~(3). Applying the same argument to $[O(p^i),O(p^j)]$ and using $[\mathfrak{l},\mathfrak{l}]=\mathfrak{l}$ gives~(4) (\lean{Perfect/\allowbreak{}}).
\end{proof}

\subsection{Multiplicity}

\begin{proposition}\label{prop:affmult}
The family $O$ has multiplicity $\delta$ for some $\delta>0$.
\end{proposition}

\begin{lemma}\label{lem:shal}
Let $N\subset\Gam$ be a normal subgroup such that $\Gam/N$ is perfect, and let $P\subset\Gam$ be a normal subgroup whose image modulo $N$ is a nilpotent group of $p$-power exponent. Suppose every nontrivial complex representation of $\Gam$ trivial on $P$ has dimension at least $m/2$. Then every nontrivial irreducible complex representation of $\Gam$ trivial on $N$ has dimension $k$ with $m\le 2k^2$ or $p\le k$.
\end{lemma}

\begin{proof}
Let $\tau$ be the representation. The group $\Gam/P$ acts by conjugation on the commutant of $\tau(P)$, whose dimension is at most $k^2$. If this action is nontrivial, $m\le 2k^2$. Otherwise the commutant consists of scalars by Schur's lemma. Then $\tau(P)$ is nonabelian, since otherwise every operator would be scalar and $\tau$ would be trivial on the perfect group $\Gam/N$. The last term of the lower central series of $\tau(P)$ is central, which yields a Heisenberg pair and $k\ge p$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:affmult}]
This is~\cite[Proposition~18]{SG19} without simple connectedness. We use the following independence of primes. For a fixed $b$ and every modulus $r$ prime to $p$, $O(p^b)\subset O(r)O(p^n)$: realize the lifts in the proof of Proposition~\ref{prop:perfopen} by elements trivial in the adjoint model modulo the primes of $r$, raise them to a power $B!\,B_0$ times a number prime to $p$ to enter $O(r)$, and repeat the filling inside $O(r)$. For large $p$ and $n$ below a fixed bound, $\Gam=O(r)O(p^n)$. Here a term of the derived series of a suitable subgroup lies in $O(r)$ and covers the adjoint reduction at $p$. A normal subgroup covering the Levi reduction realizes every vector by commutators with pure vectors, hence every layer of $\rr$ by commutators, and so covers $O(p^n)$. The same argument shows that $\pi_{p^n}(\Gam)$ is perfect for large $p$ (\lean{PerfectMult/\allowbreak{}}).

As in Proposition~\ref{prop:mult}, take $D_p=O(q/p^n)$ for $p^n\exdiv q$. If $n$ is large, Proposition~\ref{prop:perfopen} gives $x,y\in O(p^{\lfloor n/3\rfloor+1})$ such that $[x,y]^{p^{\lfloor n/6\rfloor}}$ acts nontrivially, a Heisenberg pair with fan of size $p^{\lfloor n/6\rfloor+1}$. If $n$ is bounded and $p$ is large, choose an irreducible subrepresentation $U$ of $D_p$ in $W$ and take for $W'$ the multiplicity space of $U$ in $W$. Lemma~\ref{lem:shal} with $P=P_p$ and $m=p^\kappa$ from Lemma~\ref{lem:quasi} gives $\dim U\ge p^{1/L}$ for a fixed $L$. The conclusion follows as before (\lean{PerfectMult/\allowbreak{}Main\allowbreak{}.lean}).
\end{proof}

\subsection{Propagation down the radical}

\begin{definition}\label{def:niltower}
A \emph{nilpotent tower} over a subgroup $K$ modulo $Q$, with ranks $d_0,\dots,d_{R-1}$ and constants $s,t$, consists of subgroups $U_0\supset\dots\supset U_R\supset K$ and homomorphisms $\psi_i\colon U_i\to(\Z/Q\Z)^{d_i}$ vanishing on $U_{i+1}$ for $i<R$, together with maps $\beta_i$ for $i+1<R$ such that $[g,h]\in U_{i+1}$ and $\psi_{i+1}([g,h])=\beta_i(\psi_i(g),\psi_0(h))$ for $g\in U_i$, $h\in U_0$, $\beta_i(au,bv)=ab\,\beta_i(u,v)$ for integers $a,b\ge 0$, and every $sw$ is a sum of $t$ values of $\beta_i$.
\end{definition}

\begin{lemma}\label{lem:prop}
Let $K$ have finite index and $Q,e,s\ge 1$. If $X\subset U_0$ and $\psi_0(X)\supset e(\Z/Q\Z)^{d_0}$, then for a constant $C$ depending only on $R$ and $t$,
\[
Q^{\sum_i d_i}\le(es)^{\sum_i(i+1)d_i}\,\abs{\ball{X}{C}\cap U_0}_K.
\]
\end{lemma}

This is an abstract form of~\cite[Lemma~25]{SG19}.

\begin{proof}
By induction, products of $t$ commutators show that a bounded ball in $X$ inside $U_i$ maps onto a set containing $e^{i+1}s^i(\Z/Q\Z)^{d_i}$. Multiplying these sets layer by layer gives the bound.
\end{proof}

For every modulus $Q$ there is a nilpotent tower over $O(Q)$ modulo $Q$ in which $U_i$ consists of the $g$ congruent modulo $Q$ to $\exp x$ for some $x\in\rr_i$ with $\exp x\in\Mat_d(\Zs)$. The maps $\psi_i$ are fixed multiples of rational coordinates on $\rr_i/\rr_{i+1}$, with $\psi_0$ a multiple of $\varphi$, and $d_i$, $s$, $t$ do not depend on $Q$ (\lean{Return/\allowbreak{}NilMat\allowbreak{}.lean}, \lean{Return/\allowbreak{}NilGrp\allowbreak{}.lean}).

\subsection{Coordinates on the Levi kernel}

\begin{lemma}\label{lem:root}
For all large primes $p\nmid q_0$ the following holds. If $a,b\in\GL_d(\Zs)$ are unipotent modulo $p$ and $a^{p^k}\equiv b^{p^k}\pmod{p^{k+m}}$, then $a\equiv b\pmod{p^m}$.
\end{lemma}

\begin{proof}
Write $a=1+u$, $b=1+w$. Then $a^p-b^p=\Phi(a-b)$ with $\Phi(x)=\sum_{i<p}a^ixb^{p-1-i}=\sum_{j<p}\binom{p}{j+1}\sum_{i\le j}u^ixw^{j-i}$. For $p>4d$ the term $j=p-1$ is two levels deeper than $x$, because $u^d$ and $w^d$ vanish modulo $p$. The remaining terms equal $p(1+\Psi)(x)$, where $\Psi$ raises the total degree in $u$ and $w$ and so $1+\Psi$ preserves depths. Hence $\Phi$ lowers the depth of $x$ by exactly one (\lean{Return/\allowbreak{}RootsAbstract\allowbreak{}.lean}).
\end{proof}

\begin{lemma}\label{lem:vecfill}
For every affine model there is $c_0\ge 1$ such that for every modulus $q$ and every $w\in\Z^n$ the vector $c_0w$ is a pure vector modulo $q$.
\end{lemma}

\begin{proof}
At each prime $p\mid q$ we find an element realizing the vector at $p$ and lying in $K_A$ at the other primes. At large $p$ the elements lying in $K_H$ at the other primes cover the Levi reduction modulo $p$, and iterated commutators with them produce every vector. At small $p$, apply Lemma~\ref{lem:cob} to $v$ modulo the module generated by the pure vectors and extend the resulting coboundary relation to all of $\Gam$. Since the pairs $(\sigma(g)-1,v(g))$ span $E_f\times V$, the pure vectors then generate a lattice of bounded depth. This gives seeds, which are isolated by commutators and filled as in Lemma~\ref{lem:vfill} (\lean{Affine/\allowbreak{}Openness\allowbreak{}.lean}, \lean{Perfect/\allowbreak{}VecFill\allowbreak{}.lean}).
\end{proof}

Fix a linear surjection $\iota\colon\Q^N\to\rr$ with $N=\sum_id_i$ such that $\exp\iota(z)$ and $\varphi(\iota(z))$ have entries in $\Zs$ for $z\in\Z_{\ge 0}^N$. We say that $z\in\Z_{\ge 0}^N$ gives \emph{coordinates} of $g$ modulo $q$ if $g\equiv\exp\iota(z)$ and $v(g)\equiv\varphi(\iota(z))$ modulo $q$. For fixed $k$ let $\theta(q)=\prod_{p\mid q}p^{v_p(q)+k}$.

\begin{lemma}\label{lem:coords}
There are $k$, $c_1\ge 1$, $B_1\ge 1$ and a fixed normal subgroup $\Gam_s$ of finite index with the following property. For a modulus $q$ let $H(q)=K_H(\theta(q))$ and $U(q)=H(q)\cap\Gam_s\cap\bigcap_{p\mid q}P_p$, where $P_p=\Gam$ for small $p$. Then $[\Gam(p):P_p]\le B_1$ for $p\mid q$, and every $g\in U(q)$ has coordinates $z$ modulo $q$ such that every $z'\equiv z\pmod{qc_1}$ also gives coordinates of $g$ modulo $q$.
\end{lemma}

\begin{proof}
It suffices to treat $q=p^m$ and combine by the Chinese remainder theorem. Given a deep element $h=g^{p^j}$ whose adjoint logarithm is deep, subtract from $\log h$ a fixed linear lift of its image in $\g$. The remainder lies in $\rr\otimes\Q_p$ and is close to $\log h$. Its image under $\varphi$ is close to $v(h)$, and dividing by $p^j$ gives $z$ (\lean{Return/\allowbreak{}Core\allowbreak{}.lean}).

Let $c_1=\prod p^k$ over the small primes and $\Gam_s=O(c_1)\cap K_A(c_1)$. At small primes take $j=0$. At large primes $g\in P_p$ is unipotent modulo $p$. Take $j=17$ and descend from $g^{p^{17}}$ to $g$ by Lemma~\ref{lem:root} (\lean{Return/\allowbreak{}Local\allowbreak{}.lean}).
\end{proof}

\subsection{Conclusion}

\begin{proposition}\label{prop:affret}
If $O$ has multiplicity $\delta>0$ and $K_A$ has covering growth, then $\Gam$ has super-approximation.
\end{proposition}

\begin{proof}
Apply covering growth at the modulus $\theta(q)\le q^{k+1}$. This gives $r\exdiv q$, $e\mid\theta(r)$ and a ball $Y$ covering $K_A(\theta(r))$ inside $K_A(e)$, with loss $\lambda=e\,\theta(q/r)\le\theta(q)^{\tau'}$. Let $H=H(r)$.

Let $b=[\Gam:\Gam_s]\,B_1!$ and let $X$ be the set of $y^b\in U(r)$ with $y\in Y$. For $w\in\Z^n$ take $g$ realizing the pure vector $c_0w$ modulo $\theta(r)$ by Lemma~\ref{lem:vecfill}. Then $g^e\in K_A(e)$, so some $y\in Y$ is congruent to $g^e$ and $y^b\in X$ has vector $bc_0e\,w$. Thus $X$ fills a fixed multiple of $e$ times the top layer of the tower over $O(r)$ restricted to $H$.

Elements of $U(r)$ with the same coordinates are congruent, so $[H:H\cap O(r)]\le C_1B_1^{\omega(r)}r^N$. Moreover $[\Gam:HO(r)]$ is at most $[\Gam:K_A(e)]\,\abs{Y}_{HO(r)}$ and $[\Gam:O(q/r)]\le\lambda^M$. Multiplying representatives of the cosets of $HO(r)$ met by $Y$ with the set given by Lemma~\ref{lem:prop}, we find fixed $C_2,k_2,W$ with
\[
[\Gam:O(q)]\le C_2B_1^{\omega(q)}\lambda^{k_2}\,\abs{\ball{Y}{W}}_{O(q)}.
\]
For small $\tau'$ and large $q$ this gives growth for $O$, and Corollary~\ref{cor:machine} applies (\lean{Return/\allowbreak{}Global\allowbreak{}.lean}, \lean{Return/\allowbreak{}Assembly\allowbreak{}.lean}).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:gap} and Corollary~\ref{cor:ss}]
Necessity in Theorem~\ref{thm:main} is Proposition~\ref{prop:nec}. For sufficiency, finite groups are covered by Lemma~\ref{lem:transfer}. Otherwise pass by the same lemma to the subgroup given by Proposition~\ref{prop:affbuild}. In the first case apply Corollary~\ref{cor:grows}. In the second apply Corollary~\ref{cor:covers} and Propositions~\ref{prop:affmult} and~\ref{prop:affret}. Theorem~\ref{thm:gap} follows from Proposition~\ref{prop:gap}, and Corollary~\ref{cor:ss} from Lemma~\ref{lem:ssperf} (\lean{Assembly/\allowbreak{}Chain\allowbreak{}.lean}).
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

\subsection{Code and verification}
The Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0, Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e577feb1a49566\allowbreak{}71bc04ac18aaaf8cd842} and the TauCeti library~\cite{TauCeti} at commit \texttt{d91980bdc255e6e50506\allowbreak{}be147ad9bcb88eb9fcc0}, both fetched as dependencies. The file \lean{Challenge\allowbreak{}.lean} contains the definitions behind Theorems~\ref{thm:main} and~\ref{thm:gap} and Corollary~\ref{cor:ss}, together with their statement, and imports only Mathlib. The proof is in \lean{Solution\allowbreak{}.lean} and in the 324 modules under the directory \lean{SuperApproximation}; together with \lean{Challenge\allowbreak{}.lean} these files have 91,904 lines, headers included. The development is too large to accompany this paper. The ancillary file \lean{anc/\allowbreak{}lean/\allowbreak{}Challenge\allowbreak{}.lean} is a copy of the definitions and the statement, and the full proof is at the cited commit.

The script \lean{scripts/\allowbreak{}verify\allowbreak{}.sh} of the repository confirms that all dependencies are at their pinned commits and runs \texttt{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot\allowbreak{}.sound} and \lean{Classical\allowbreak{}.choice}. In the default mode of the script, which was run on 1 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}.

The module \lean{Sanity} contains checks on the meaning of the definitions. It shows that $1/2$ lies in $\Z[1/2]$ and $1/3$ does not, that reduction modulo $q$ respects denominators prime to $q$ and sends $1/2$ to $8$ modulo $15$, and that two adjacent vertices of a $6$-cycle have two boundary edges. It shows that Definition~\ref{def:sa} is a lower bound on the Cheeger ratio and covers the moduli with large prime factors, that perfectness of a subgroup means density of its abstract derived group, that the first clause of Theorem~\ref{thm:gap} bounds the supremum of the spectrum below $1$ and that the second bounds eigenvalues of the lazy walk in absolute value. It also records that an infinite $\Gam$ forces $d\ge 1$ and $\Om\ne\emptyset$. This module is built with the project and lies outside the comparison.

\subsection{Table of correspondences}
Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. Files are given relative to \lean{SuperApproximation}, except \lean{Solution}. The first component of each namespace, one of \lean{SuperApproximation}, \lean{Shared}, \lean{Expansion}, \lean{Calculus}, \lean{StrongApprox}, \lean{ProductTheory}, \lean{SumProduct} and \lean{ModelSetup}, is omitted. The ancillary file \lean{anc/\allowbreak{}correspondence\allowbreak{}.csv} gives full names and line numbers. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, and \emph{composition} that the fact follows from the listed declarations by elementary steps, usually by applying one to the others.

{\footnotesize
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main} & \lean{super\_\allowbreak{}approximation\_\allowbreak{}iff\_\allowbreak{}isPerfect} & \lean{Solution} \\
Theorem~\ref{thm:gap} & \lean{super\_\allowbreak{}approximation\_\allowbreak{}iff\_\allowbreak{}isPerfect} & \lean{Solution} \\
Corollary~\ref{cor:ss} & \lean{super\_\allowbreak{}approximation\_\allowbreak{}iff\_\allowbreak{}isPerfect} & \lean{Solution} \\
Definition~\ref{def:sa} & \lean{SuperApprox} & \lean{Definitions} \\
Definition~\ref{def:alg} & \lean{IsPerfect}, \lean{IsSemisimple}, \lean{IsAbsAlmostSimple} & \lean{Definitions} \\
Definition~\ref{def:kfam} & \lean{KFam}, \lean{KComm} & \lean{Shared/\allowbreak{}Definitions} \\
Definition~\ref{def:heavy} & \lean{Heavy}, \lean{KGrowth}, \lean{KMult} & \lean{Shared/\allowbreak{}Definitions} \\
Definition~\ref{def:variants} & \lean{BoundedGrowth}, \lean{CommWidth}, \lean{DeepGrowth}, \lean{DeepCover}, \lean{CoverGrowth} & \lean{Shared/\allowbreak{}Definitions} \\
Lemma~\ref{lem:sq} & \lean{sq\_\allowbreak{}walk\_\allowbreak{}le} & \lean{Shared/\allowbreak{}Kernels} \\
Lemma~\ref{lem:transfer} & \lean{transferUp}, \lean{transferDown} & \lean{Expansion/\allowbreak{}Transfer}, \lean{Expansion/\allowbreak{}Down} \\
Lemma~\ref{lem:abelian} & \lean{exists\_\allowbreak{}abelian\_\allowbreak{}bound} & \lean{Algebraic/\allowbreak{}Abelian} \\
Proposition~\ref{prop:nec} & \lean{necessity}, \lean{transferDown} & \lean{Algebraic/\allowbreak{}Necessity}, \lean{Expansion/\allowbreak{}Down} \\
Lemma~\ref{lem:ssperf} & \lean{semisimplePerfect} & \lean{Algebraic/\allowbreak{}Semisimple} \\
Proposition~\ref{prop:machine} & \lean{KFam\allowbreak{}.gap}, \lean{Tower\allowbreak{}.gap\_\allowbreak{}of\_\allowbreak{}growth} & \lean{Shared/\allowbreak{}Lift}, \lean{Expansion/\allowbreak{}Tower} \\
Lemma~\ref{lem:flat} & \lean{flattening} & \lean{Expansion/\allowbreak{}Flatten} \\
Lemma~\ref{lem:sx} & \lean{bound\_\allowbreak{}of\_\allowbreak{}mult} & \lean{Expansion/\allowbreak{}Multiplicity} \\
Corollary~\ref{cor:machine} & \lean{superApprox\_\allowbreak{}of\_\allowbreak{}kgrowth} & \lean{Shared/\allowbreak{}Lift} \\
Lemma~\ref{lem:finer} & \lean{KGrowth\allowbreak{}.finer} & \lean{Shared/\allowbreak{}Lift} \\
Proposition~\ref{prop:gap} & \lean{ProfiniteGap\allowbreak{}.spectralGap\_\allowbreak{}of\_\allowbreak{}superApprox} & \lean{Gap/\allowbreak{}Profinite} \\
Definition~\ref{def:lie} & \lean{LieModel} & \lean{Shared/\allowbreak{}Definitions} \\
Definition~\ref{def:model} & \lean{Model} & \lean{Shared/\allowbreak{}Definitions} \\
Definition~\ref{def:linked} & \lean{Linked} & \lean{Shared/\allowbreak{}Definitions} \\
Proposition~\ref{prop:setup} & \lean{setup'} & \lean{Setup/\allowbreak{}Closed} \\
Corollary~\ref{cor:lift} & \lean{lift} & \lean{Shared/\allowbreak{}Lift} \\
Lemma~\ref{lem:jordan} & \lean{jordan\_\allowbreak{}mod} & \lean{Nori/\allowbreak{}Lift} \\
Proposition~\ref{prop:nori} & \lean{large\_\allowbreak{}nori}, \lean{NoriAt} & \lean{Nori/\allowbreak{}Nori} \\
Proposition~\ref{prop:strong} & \lean{strong}, \lean{noCommon} & \lean{Nori/\allowbreak{}Strong} \\
Lemma~\ref{lem:quasi} & \lean{quasi} & \lean{Nori/\allowbreak{}Quasi} \\
Lemma~\ref{lem:layers} & \lean{layers} & \lean{Nori/\allowbreak{}Layers} \\
Proposition~\ref{prop:open} & \lean{openness'} & \lean{Assembly/\allowbreak{}Assemble} \\
Proposition~\ref{prop:mult} & \lean{mult} & \lean{Multiplicity/\allowbreak{}Main} \\
Lemma~\ref{lem:fan} & \lean{prod\_\allowbreak{}le\_\allowbreak{}finrank} & \lean{Multiplicity/\allowbreak{}Fan} \\
Proposition~\ref{prop:escape} & \lean{escape}, \lean{zariski} & \lean{Escape/\allowbreak{}Escape}, \lean{Algebraic/\allowbreak{}Component} \\
Lemma~\ref{lem:furst} & \lean{Esc\allowbreak{}.Proj\allowbreak{}.no\_\allowbreak{}invariant\_\allowbreak{}measure} & \lean{Escape/\allowbreak{}Furstenberg} \\
Lemma~\ref{lem:nomeas} & \lean{Esc\allowbreak{}.FurstHyp\allowbreak{}.escapes} & \lean{Escape/\allowbreak{}Gap} \\
Lemma~\ref{lem:subspace} & \lean{decays\_\allowbreak{}subspace}, \lean{escape} & \lean{Escape/\allowbreak{}Hyperplane}, \lean{Escape/\allowbreak{}Escape} \\
Definition~\ref{def:orbit} & \lean{SpanningOrbit}, \lean{Primitive} & \lean{Shared/\allowbreak{}Definitions} \\
Proposition~\ref{prop:nonconc} & \lean{Chain\allowbreak{}.nonConc}, \lean{affNonConc} & \lean{Assembly/\allowbreak{}Chain}, \lean{Affine/\allowbreak{}AdjointForms} \\
Corollary~\ref{cor:sel} & \lean{Chain\allowbreak{}.selection} & \lean{Assembly/\allowbreak{}Chain} \\
Proposition~\ref{prop:bounded} & \lean{Chain\allowbreak{}.bounded}, \lean{Chain\allowbreak{}.commWidth} & \lean{Assembly/\allowbreak{}Chain} \\
Lemma~\ref{lem:gowers} & \lean{gowers} & \lean{Multiscale/\allowbreak{}Gowers} \\
Proposition~\ref{prop:product} & \lean{product}, \lean{strong}, \lean{quasi}, \lean{gowers} & \lean{Product/\allowbreak{}Main}, \lean{Nori/\allowbreak{}Strong}, \lean{Nori/\allowbreak{}Quasi}, \lean{Multiscale/\allowbreak{}Gowers} \\
Theorem~\ref{thm:varju} & \lean{varju} & \lean{Multiscale/\allowbreak{}Varju} \\
Lemma~\ref{lem:factors} & \lean{Chain\allowbreak{}.factors} & \lean{Assembly/\allowbreak{}Chain} \\
Lemma~\ref{lem:cosets} & \lean{Chain\allowbreak{}.cosets} & \lean{Assembly/\allowbreak{}Chain} \\
Lemma~\ref{lem:ahom} & \lean{exists\_\allowbreak{}monoidHom\_\allowbreak{}of\_\allowbreak{}homDefect}, \lean{almostHom\_\allowbreak{}dichotomy} & \lean{Bilinear/\allowbreak{}AlmostHom} \\
Lemma~\ref{lem:bilin} & \lean{bilin\_\allowbreak{}cover} & \lean{Bilinear/\allowbreak{}BilinearCover} \\
Theorem~\ref{thm:sp} & \lean{sumProdCard} & \lean{SumProduct/\allowbreak{}Main} \\
Lemma~\ref{lem:exp} & \lean{expCalc} & \lean{Calculus/\allowbreak{}PadicExp} \\
Lemma~\ref{lem:sum} & \lean{exactSum} & \lean{Calculus/\allowbreak{}PadicExp} \\
Lemma~\ref{lem:central} & \lean{central} & \lean{Local/\allowbreak{}Central} \\
Definition~\ref{def:fills} & \lean{Sys}, \lean{Sys\allowbreak{}.Fills} & \lean{Calculus/\allowbreak{}Window} \\
Lemma~\ref{lem:fill} & \lean{LieLat\allowbreak{}.exact\_\allowbreak{}fill} & \lean{Calculus/\allowbreak{}Fill} \\
Lemma~\ref{lem:deepen} & \lean{Sys\allowbreak{}.deepen} & \lean{Calculus/\allowbreak{}Deepen} \\
Lemma~\ref{lem:spread} & \lean{Sys\allowbreak{}.Summer\allowbreak{}.spread} & \lean{Calculus/\allowbreak{}Spread} \\
Lemma~\ref{lem:shift} & \lean{Sys\allowbreak{}.Summer\allowbreak{}.common\_\allowbreak{}shift} & \lean{Calculus/\allowbreak{}Shift} \\
Lemma~\ref{lem:lin} & \lean{LieLat\allowbreak{}.linearize\_\allowbreak{}pi} & \lean{Calculus/\allowbreak{}Linearize} \\
Definition~\ref{def:cfg} & \lean{Ad\allowbreak{}.Cfg}, \lean{Ad\allowbreak{}.Cfg\allowbreak{}.Thin} & \lean{Local/\allowbreak{}Setup} \\
Proposition~\ref{prop:local} & \lean{localC}, \lean{Gl\allowbreak{}.LocGen'}, \lean{Gl\allowbreak{}.LocAt} & \lean{Local/\allowbreak{}Closed}, \lean{Gluing/\allowbreak{}LocalInterfaceGiven}, \lean{Gluing/\allowbreak{}LocalInterface} \\
Lemma~\ref{lem:cpoly} & \lean{Ad\allowbreak{}.nonempty\_\allowbreak{}cpoly}, \lean{Ad\allowbreak{}.CPoly}, \lean{central} & \lean{Local/\allowbreak{}CentralPolynomial}, \lean{Local/\allowbreak{}Central} \\
Lemma~\ref{lem:contract} & \lean{Ad\allowbreak{}.Cfg\allowbreak{}.exists\_\allowbreak{}contract} & \lean{Local/\allowbreak{}CentralPolynomial} \\
Lemma~\ref{lem:dirs} & \lean{Ad\allowbreak{}.Cfg\allowbreak{}.exists\_\allowbreak{}dirs} & \lean{Local/\allowbreak{}Dirs} \\
Proposition~\ref{prop:deep} & \lean{deepCover'}, \lean{deep'} & \lean{Local/\allowbreak{}Closed} \\
Lemma~\ref{lem:classify} & \lean{Gl\allowbreak{}.LHom\allowbreak{}.classify} & \lean{Gluing/\allowbreak{}Linear} \\
Lemma~\ref{lem:mism} & \lean{Gl\allowbreak{}.mism\_\allowbreak{}wit} & \lean{Gluing/\allowbreak{}Linear} \\
Lemma~\ref{lem:seed} & \lean{Gl\allowbreak{}.Rnd\allowbreak{}.exists\_\allowbreak{}seed}, \lean{Gl\allowbreak{}.Sec\allowbreak{}.dich} & \lean{Gluing/\allowbreak{}Seed}, \lean{Gluing/\allowbreak{}Sections} \\
Lemma~\ref{lem:glue} & \lean{Gl\allowbreak{}.GlIn\allowbreak{}.glue}, \lean{Gl\allowbreak{}.GlIn\allowbreak{}.round} & \lean{Gluing/\allowbreak{}Glue} \\
Proposition~\ref{prop:ladder} & \lean{ladder}, \lean{coverLadder} & \lean{Shared/\allowbreak{}Ladder}, \lean{Shared/\allowbreak{}CoverLadder} \\
Corollary~\ref{cor:grows} & \lean{Chain\allowbreak{}.linked}, \lean{deep'}, \lean{mult} & \lean{Assembly/\allowbreak{}Chain}, \lean{Local/\allowbreak{}Closed}, \lean{Multiplicity/\allowbreak{}Main} \\
Definition~\ref{def:aff} & \lean{AffModel} & \lean{Shared/\allowbreak{}Definitions} \\
Definition~\ref{def:afflink} & \lean{AffLink}, \lean{QuotLink}, \lean{LeviAt} & \lean{Shared/\allowbreak{}AffineLink}, \lean{Shared/\allowbreak{}PerfectOpenness} \\
Proposition~\ref{prop:affbuild} & \lean{affBuild'} & \lean{AffineBuild/\allowbreak{}Main} \\
Proposition~\ref{prop:cocycle} & \lean{cocycle} & \lean{Cocycles/\allowbreak{}Main} \\
Corollary~\ref{cor:vecsel} & \lean{vecSelection}, \lean{Chain\allowbreak{}.selection} & \lean{Affine/\allowbreak{}NonConcentration}, \lean{Assembly/\allowbreak{}Chain} \\
Proposition~\ref{prop:affbounded} & \lean{Chain\allowbreak{}.affBounded}, \lean{Chain\allowbreak{}.affCommWidth} & \lean{Assembly/\allowbreak{}Chain} \\
Lemma~\ref{lem:contractid} & \lean{cas\_\allowbreak{}contract} & \lean{Affine/\allowbreak{}Algebra} \\
Lemma~\ref{lem:cob} & \lean{CChart\allowbreak{}.exists\_\allowbreak{}cob}, \lean{Chart}, \lean{CChart} & \lean{Affine/\allowbreak{}Coboundary}, \lean{Affine/\allowbreak{}Chart} \\
Lemma~\ref{lem:vfill} & \lean{Loc\allowbreak{}.fill} & \lean{Affine/\allowbreak{}Fill} \\
Lemma~\ref{lem:clean} & \lean{Board\allowbreak{}.clean}, \lean{Loc\allowbreak{}.clean\_\allowbreak{}step} & \lean{Affine/\allowbreak{}Board}, \lean{Affine/\allowbreak{}Fill} \\
Proposition~\ref{prop:affdeep} & \lean{affDeep'}, \lean{deepCover'} & \lean{Assembly/\allowbreak{}AffineDeep}, \lean{Local/\allowbreak{}Closed} \\
Lemma~\ref{lem:levsec} & \lean{exists\_\allowbreak{}levSec}, \lean{openness'} & \lean{Extraction/\allowbreak{}Cover}, \lean{Assembly/\allowbreak{}Assemble} \\
Lemma~\ref{lem:xseeds} & \lean{XSys\allowbreak{}.seeds}, \lean{XSys\allowbreak{}.dich}, \lean{ExtSys\allowbreak{}.seeds} & \lean{Extraction/\allowbreak{}System}, \lean{Extraction/\allowbreak{}Abstract} \\
Lemma~\ref{lem:xcore} & \lean{XSys\allowbreak{}.core} & \lean{Extraction/\allowbreak{}Core} \\
Corollary~\ref{cor:covers} & \lean{Chain\allowbreak{}.covers}, \lean{affDeep'} & \lean{Assembly/\allowbreak{}Chain}, \lean{Assembly/\allowbreak{}AffineDeep} \\
Proposition~\ref{prop:perfopen} & \lean{perfOpen'}, \lean{DeepTower} & \lean{Perfect/\allowbreak{}Closed}, \lean{Shared/\allowbreak{}PerfectOpenness} \\
Proposition~\ref{prop:affmult} & \lean{affMult'} & \lean{PerfectMult/\allowbreak{}Closed} \\
Lemma~\ref{lem:shal} & \lean{Ret\allowbreak{}.Shal\allowbreak{}.bound}, \lean{Ret\allowbreak{}.QuasiOn} & \lean{PerfectMult/\allowbreak{}Shallow} \\
Definition~\ref{def:niltower} & \lean{Ret\allowbreak{}.NilTower} & \lean{Return/\allowbreak{}Definitions} \\
Lemma~\ref{lem:prop} & \lean{Ret\allowbreak{}.NilTower\allowbreak{}.prop} & \lean{Return/\allowbreak{}Propagation} \\
Lemma~\ref{lem:root} & \lean{root} & \lean{Return/\allowbreak{}Roots} \\
Lemma~\ref{lem:vecfill} & \lean{vecFill'} & \lean{Perfect/\allowbreak{}VecFillClosed} \\
Lemma~\ref{lem:coords} & \lean{Ret\allowbreak{}.Loc\allowbreak{}.nonempty\_\allowbreak{}gsys}, \lean{Ret\allowbreak{}.Loc\allowbreak{}.GSys}, \lean{Ret\allowbreak{}.Loc\allowbreak{}.GSys\allowbreak{}.coord}, \lean{root} & \lean{Return/\allowbreak{}Main}, \lean{Return/\allowbreak{}Global}, \lean{Return/\allowbreak{}Roots} \\
Proposition~\ref{prop:affret} & \lean{affRet} & \lean{Return/\allowbreak{}Closed} \\
\end{longtable}
}

\subsection{Differences between the text and the formal statements}

\emph{The main statement.} Theorems~\ref{thm:main} and~\ref{thm:gap} and Corollary~\ref{cor:ss} are clauses of one Lean theorem. For the first two the formal statement also assumes $d\ge 1$, which follows from the infiniteness of $\Gam$. A rational number lies in $\Zs$ when its denominator divides a power of $q_0$, and $\pi_q$ is a map into $\Mat_d(\Z/q\Z)$ that inverts denominators. The vertices and generators of the Cayley graph are sets of such matrices.

\emph{Algebraic groups.} The closure $\Gc$ is the set of points of $\GL_d(\Qb)$ at which every polynomial in the matrix entries vanishing on $\Gam$ vanishes. For a set of rational points this agrees with the closure over $\Q$. A set is irreducible when it is nonempty and, whenever a product of two polynomials vanishes on it, one of the factors does. The predicates of Definition~\ref{def:alg} are stated for arbitrary sets of points.

\emph{The spectral gap.} The predicate \lean{SpectralGap} asserts that the embedding of $\Gam$ into $\prod_{p\nmid q_0}\GL_d(\Z_p)$, the subgroup formed by its closure, a left invariant probability measure on it and the operator $T$ exist, and that the gap holds for every choice of them. The space $L^2$ consists of complex functions and the spectrum is taken over $\R$. The bound on $(1+T)/2$ is written $\norm{(f+Tf)/2}\le c'\norm{f}$ for some $c'<1$.

\emph{Organization.} Most intermediate results are propositions whose names end in \lean{C}. A declaration proving one of them often takes others as hypotheses, and all hypotheses used for the main theorem are discharged in the assembly. Statements about every adjoint or affine model are quantified through \lean{ForModels} and \lean{ForAff}. Where the text speaks of a quotient $\Gam/K$, Lean often quantifies over every surjective homomorphism with kernel $K$ (\lean{Presents}).

\emph{Walks and kernels.} The mass $\mu_n(A)$ is the proportion of words of length $n$ in $\Om$ whose product lies in $A$. Definition~\ref{def:kfam} combines \lean{KFam}, which imposes the commutator condition only for $k=2j$, with \lean{KComm}, which imposes it for all $k\le 2j$. The latter is used mainly by the ladder of Proposition~\ref{prop:ladder}. The counterpart of Proposition~\ref{prop:machine} gives the gap on every quotient of $\Gam/K(q)$, and the underlying \lean{Tower\allowbreak{}.gap\_\allowbreak{}of\_\allowbreak{}growth} is proved for an abstract tower of finite quotients. Lemma~\ref{lem:finer} assumes only that $J$ is a family of kernels. Lemma~\ref{lem:abelian} says that no $M$ elements have distinct images in an abelian group.

\emph{The adjoint model.} In \lean{LieModel} the bracket is given by the map $\ad$, the factors and centroids by actions of number fields whose idempotents are orthogonal and sum to $1$, $E$ is the centralizer of these actions and $Z$ the set of sums of their values. A place is represented by an integral lift in $Z$ of the idempotent, and $\Gc^+(\F_p)$ is the submonoid generated by the indicated matrices. Besides the conditions of Definition~\ref{def:model}, \lean{Model} records that the matrices $\rho(g)$ span $E$ and stores the kernels $\Gam(q)$. Depth $a$ over $\Q_p$ means that every entry has norm at most $p^{-a}$, and divisibility by $m$ in $\Zs$ is the predicate \lean{DvdS}. Proposition~\ref{prop:setup} is proved in Lean but lies off the path of the final proof, which uses Proposition~\ref{prop:affbuild}.

\emph{Strong approximation.} Proposition~\ref{prop:nori} is the clause \lean{full} of the structure \lean{NoriAt}, which also contains statements on restriction to a factor, simplicity, nontriviality and invariant subspaces. Proposition~\ref{prop:strong} merges two declarations with separate thresholds $p_0$. The independence of the places above $p$ is expressed by the existence, for each place and each $g$, of an element that agrees with $g$ at that place and is trivial at the others.

\emph{Escape.} In Lemma~\ref{lem:nomeas} the generating set is assumed nonempty, as it is under the hypotheses. The counterpart of Lemma~\ref{lem:subspace} is proved for subspaces of dimension at most a given $k$; taking $k=r$ gives the statement.

\emph{Sum-product.} In Theorem~\ref{thm:sp} the set $A$ is an indexed finite family, membership in $p^n\mathcal{O}_i$ is expressed through the spectral norm, and the lower bound on the number of classes is imposed on every set of representatives. The interface allows a lower threshold for $W$, which the proof sets to $0$.

\emph{Calculus and windows.} Lemma~\ref{lem:exp} lists the main clauses of \lean{ExpCalcC}, which also bounds the depths of products and commutators and compares distances in the group and in the Lie algebra. The counterpart of Lemma~\ref{lem:sum} adds that $w(\exp x_1,\dots,\exp x_N)-1$ has depth $a$. In \lean{Sys} the logarithms are maps on the whole group and the depths are integers. Lemmas~\ref{lem:spread} and~\ref{lem:shift} assume that the exact-sum word has at least twice as many arguments as there are chains or elements $w_j$.

\emph{Local construction and gluing.} The interface \lean{LocGen'} for Proposition~\ref{prop:local} has a lower bound for the uniform loss $c$, which the construction sets to $0$. Lemma~\ref{lem:classify} holds in Lean for $z,a\ge 8$. In Lemma~\ref{lem:seed} the dichotomy for defects is the abstract lemma \lean{Sec\allowbreak{}.dich}.

\emph{Implicit constants.} Several radii and depths that the text leaves implicit are explicit in Lean: $(3\ell+1)^{R+1}L$ in Lemma~\ref{lem:spread}, where $\ell$ is the length of the exact-sum word and $L$ the given radius; $3\ell B+4B+4$ in Lemma~\ref{lem:seed}; the depths attached to \lean{Par}, the radius \lean{glen} and the number \lean{nsum} of arguments in Lemma~\ref{lem:glue}; \lean{coreLen} in Lemma~\ref{lem:xcore}; and \lean{propLen} in Lemma~\ref{lem:prop}.

\emph{Cocycles and extraction.} The hypotheses of Lemma~\ref{lem:cob} are collected in the structures \lean{Chart} and \lean{CChart}. Lemma~\ref{lem:clean} is proved in Lean simultaneously over a family of primes. The iteration behind Lemma~\ref{lem:xseeds} is carried out for an abstract system \lean{ExtSys} with a potential at each coordinate.

\emph{Return.} Proposition~\ref{prop:perfopen} holds for every adjoint model with the part \lean{QuotLink} of the link, which concerns $\pi$ and the radical. In Definition~\ref{def:niltower} the maps $\psi_i$ are defined on the whole group and required to be additive on $U_i$. The data of Lemma~\ref{lem:coords} are given prime by prime in \lean{GSys}.

\emph{Numbering.} Lemma~3.6 of the preprint version of~\cite{HdS24}, cited in a comment of \lean{Calculus/\allowbreak{}SumWord}, is Lemma~24 of the published version.

\subsection{Code from other sources}
The proof builds on Mathlib~\cite{Mathlib}. From the TauCeti library~\cite{TauCeti}, the work of the TauCeti contributors distributed under the Apache License~2.0, it imports auxiliary results on the logarithm of nilpotent elements, the Jacobson--Morozov theorem and representations of $\mathfrak{sl}_2$, partial derivatives of polynomials, the extension of derivations along formally \'etale maps, nilpotence criteria through traces, and the separation of points of algebras of finite type.

The following modules copy or adapt public code under the Apache License~2.0. Each file names its original and the changes made.
\begin{itemize}
\item \lean{Escape/\allowbreak{}Projective}, on projective space over a local field, and the concentration step in \lean{Escape/\allowbreak{}Furstenberg} are derived from the directory \lean{lean/\allowbreak{}OAI/\allowbreak{}Probability/\allowbreak{}CriticalPercolation} of~\cite{OAIMath}.
\item \lean{Nori/\allowbreak{}Jordan} (Jordan's theorem), \lean{Dimension/\allowbreak{}Geometry}, \lean{Dimension/\allowbreak{}Ultraproduct} and \lean{Product/\allowbreak{}Layer} (the Larsen--Pink inequality), \lean{Product/\allowbreak{}Matrices}, \lean{Product/\allowbreak{}Escape} and \lean{Product/\allowbreak{}Lie} (parts of the geometry of matrix groups), and the trace identity for alternating maps in \lean{Local/\allowbreak{}Central} are derived from~\cite{Gln}.
\item The proof in \lean{Product/\allowbreak{}Cartan} that an Engel subalgebra is a Cartan subalgebra is copied from Johan Commelin's file \lean{Mathlib/\allowbreak{}Algebra/\allowbreak{}Lie/\allowbreak{}CartanExists} in~\cite{Mathlib}, copyright 2024 Johan Commelin.
\end{itemize}

\section*{Statement on the use of AI}

The results, proofs, formalization and text of this paper were produced autonomously by AI agents. The submitter set up the multi-agent proof search in which they ran and is responsible for the submission. No human mathematical contribution is claimed. Dates are in US Eastern time.

\emph{Discovery and proof.} An agent running on Grok was exploring long-standing questions related to Serre's congruence subgroup conjecture, among them super-approximation. On the evening of 30 December 2026 it first drafted informal work on super-approximation over function fields, citing~\cite{SGV,LSG,BB}. Shortly after 11~p.m.\ the same evening it drafted an informal proof for integral subgroups with semisimple closure, by the method of equidistribution on a torus. That draft cites~\cite{SGV,BV,HdS22,HdS24,HdS25,SG17,SG19,TZ,CZ,GMM,Sab} and the published theorems of Salehi Golsefidy and Srinivas; it records the hope expressed in~\cite{HdS25} and quotes the assessment in~\cite[\S1]{TZ}. About half an hour later the agent drafted an extension to integral perfect groups, adding~\cite{TZ23} and a use of the Casimir element. Shortly before 1~a.m.\ on 31 December it drafted a proof without integrality for absolutely almost simple groups, adding~\cite{SG20,SGZ,Formanek,Razmyslov,DK}, and minutes later it completed the informal proof of the full theorem. Parts of the argument for semisimple groups and the extension to perfect groups come from these earlier drafts, whose results Theorem~\ref{thm:main} covers. The record consists of the drafts themselves. None of them mentions the announcements~\cite{SriS,SriT,SriD} or the collection~\cite{Ye}, both of which were found by the reviews and the literature search of 31 December.

\emph{Formalization.} On 1 January 2027 a team of seven agents running on Grok wrote the Lean proof. It reaches the same conclusion as the informal proof by other routes in several places: it works on $\Gam$ itself, without a simply connected cover or a free generating set; it replaces an argument through square-free expansion and the Lang--Weil bound by its own non-concentration argument; it obtains the section over the Levi factor by taking a fixed power; and it uses a cardinality form of the sum-product theorem. The proof builds on Mathlib and the TauCeti library and reuses public Lean code, credited in Appendix~\ref{app:lean}. The same day another agent running on Grok replaced the proof of one auxiliary lemma on derivations, and a further agent packaged the repository: it split the proof into modules, renamed namespaces and a few declarations, removed unused early formulations of intermediate statements, added module headers, assembled the sanity checks and wrote the documentation.

\emph{Literature search.} AI agents searched the literature on 31 December 2026, with 384 queries and lookups, and on 1 January 2027, with 307. The searches covered arXiv, including full-text search; citing works in Semantic Scholar; zbMATH and Crossref; Zenodo, DataCite, HAL, Hexagon, the Palomar registry, World Research State, Diderot, aiXiv, rStation and Left to Solve; MathOverflow; more than 260 repositories of AI-produced proofs; GitHub, including a code search; the homepages of the authors of the main papers; and the general web. They included other names for the problem, such as superstrong approximation. Two shorter searches followed. One on the evening of 1 January, with 31 queries, checked arXiv, GitHub, recent preprints and those repositories. The latest, on 2 January, checked arXiv, the versions of 21 related papers, GitHub, 264 repositories, rStation, recent preprints and the web, drawing on a check of Hexagon, Zenodo, DataCite, Crossref, the Palomar registry and author pages made the evening before. None found a proof or disproof of the statement or a new version of the source papers.

The thesis of Jincheng Tang was seen only by its abstract. Most papers were read in preprint form; where an arXiv version is given in the bibliography, numbering refers to it. The works~\cite{Lub95,SX,Gow,Var12} are known to us through later accounts, as indicated in the text, and~\cite{Formanek} only in fragments and through~\cite{DK}. The description of~\cite{Ye} rests on the reading of its notes during the search of 31 December. OpenAlex was rate limited, and the GitHub code search for citations of~\cite{SGV} failed. In the shorter search of 1 January only the top results of broad queries were read. The search cannot exclude unpublished or private work, in particular the announced work of Salehi Golsefidy and Srinivas.

\emph{Review.} Separate AI reviewers examined the informal proof on 31 December 2026, and others checked fidelity to the sources and novelty of the formal proof on 1 January 2027. Five further AI agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 1 January 2027 in its form before packaging. On the same day two more AI agents checked the citations, provenance and metadata of the repository. No human expert has reviewed this work.

\emph{Writing.} An agent running on Grok wrote this paper on 2 January 2027 from the Lean proof and its documentation, and checked its statements against the formalization.

\end{document}